\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=1in,right=1in,top=.94in,bottom=.94in]{geometry}
\usepackage{booktabs,enumitem,needspace,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage[square,numbers]{natbib}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\hypersetup{pdftitle={Computing Fair Allocations of Divisible Public Bads},pdfauthor={Benjamin Cookson, Nisarg Shah}}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\clip}{\operatorname{clip}}
\setlist{leftmargin=1.7em,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[1]
\makeatletter
\let\@date\@empty
\renewcommand{\@maketitle}{\begin{center}\vspace*{.4em}{\LARGE\@title\par}\vspace{.8em}{\large\normalfont\begin{tabular}[t]{c}\@author\end{tabular}\par}\end{center}\vspace{.5em}}
\makeatother
\title{Computing Fair Allocations of Divisible Public Bads}
\author{Benjamin Cookson\\University of Toronto\and Nisarg Shah\\University of Toronto}
\begin{document}
\maketitle

\begin{abstract}
We study the computation of fair allocations of divisible public bads, where each alternative can impose costs on several agents at once and an allocation divides one unit among the alternatives. When each agent has an alternative that imposes a cost on her alone, we show that computing a rational, strictly positive proportionally fair allocation, or equivalently a rational zero-respecting Lindahl equilibrium allocation, is PLS-complete. The problem remains PLS-complete if the probabilities may be algebraic numbers. On the same instances, computing a rational allocation in the bounded-externality core is CLS-complete. Both hardness results hold for equal entitlements, for which a core allocation of divisible private chores can be computed in strongly polynomial time. The bounded-externality core remains CLS-hard to compute even when coalitions may deviate only without imposing any cost on outsiders. In contrast, an allocation in the completion core can be computed in strongly polynomial time on all instances. Verifying membership in either core is strongly coNP-complete, but membership in the completion core can be verified in strongly polynomial time when each agent has an alternative that imposes a cost on her alone.
\end{abstract}
\begin{quote}\small\raggedright\noindent
\textbf{Disclosure:} These results were generated by \mbox{GPT-6.3 Astra}. This manuscript is almost entirely AI generated. We will upload a human readable version in some time.
\end{quote}

\section{Introduction}\label{sec:intro}
A city must close a road for repairs. A closure on one date disrupts commuters, a closure on another interferes with a street market, and a closure on a third spreads the inconvenience across several neighborhoods. If the repairs can be divided across dates, how should the city divide them? Every resident bears the consequences of the same decision, so the disruption is a \emph{public bad}.

\citet{TZ26} propose a notion of Lindahl equilibrium for divisible public bads, and \citet{CEPS26} develop a theory of their fair allocation. There are $n$ agents and $m$ alternatives, each agent has a nonnegative cost for each alternative, and an \emph{allocation} divides one unit among the alternatives. Equivalently, an allocation is a lottery over the alternatives, and agents evaluate it by their expected costs. An allocation is \emph{proportionally fair} (PF) if switching to any other allocation makes the average ratio of an agent's new cost to her current cost at least one. It is \emph{strictly positive} if every agent has a positive cost. \citet{CEPS26} show that strictly positive PF allocations are exactly the allocations of \emph{zero-respecting Lindahl equilibria}, in which an agent's personalized price for an alternative is zero whenever her cost for it is zero.

What can a coalition demand? For private chores, a coalition can take its proportional share of every chore and divide it among its members. With public bads, whatever the coalition chooses may also harm outsiders. \citet{CEPS26} propose two versions of the core that account for this externality. In the \emph{bounded-externality core} (BE core), the more cost a coalition imposes on outsiders, the less cost it may impose on its own members. In the \emph{completion core}, the coalition controls only its proportional share of the decision, and each member evaluates the remaining share at her worst possible cost. The completion core is never empty. The BE core can be empty, but on \emph{axes-cutting} instances~\citep{MV05}, in which each agent has an alternative that imposes a positive cost on her alone, a strictly positive PF allocation exists and belongs to both cores~\citep{MV05,CEPS26}.

On axes-cutting instances, \citet{CEPS26} compute an $\varepsilon$-approximate zero-respecting Lindahl equilibrium in time polynomial in the input length and $1/\varepsilon$. We ask for exact guarantees. Given rational costs, can we compute a rational allocation that is strictly positive and PF, or at least one that belongs to one of the two cores? Does it become easier to find a strictly positive PF allocation if its probabilities may be irrational?

\subsection{Our Results}\label{sec:results}
The input lists all alternatives explicitly, together with every agent's cost for each of them. Our algorithms and membership results allow agents to have arbitrary positive rational entitlements, and all our hardness results hold for equal entitlements. Following \citet{ABFSTZ26}, we define PLS, CLS and PPAD as the classes of total search problems that reduce in polynomial time to their canonical complete problems, without requiring that solutions be verifiable in polynomial time.

\begin{theorem}[Proportional fairness]\label{thm:pf}
On axes-cutting instances, computing a strictly positive PF allocation is PLS-complete, both if its probabilities must be rational and if they may be algebraic.
\end{theorem}

Hardness holds even when each alternative imposes a positive cost on at most three agents in the rational case, and on at most four agents in the algebraic case. A rational solution of polynomial bit length always exists, although the same instance can also have strictly positive PF allocations with irrational costs (\Cref{ex:irrational}). We represent an algebraic probability in the standard way, by an integer polynomial, whose coefficients are all listed, and an interval that isolates one of its roots (\Cref{sec:conventions}). Hardness is a stronger statement in the algebraic case, since every rational solution is also a valid algebraic one. We first prove it in the rational case, where the reduction is simpler. Verifying that a rational allocation is strictly positive and PF is easy, since it suffices to compare it with each single alternative.

\begin{theorem}[Bounded-externality core]\label{thm:be}
Under polynomial-time search reductions, computing a rational allocation in the BE core on axes-cutting instances is CLS-complete.
\end{theorem}

Hardness holds even when each alternative imposes a positive cost on at most two agents. It matters here that our definition of CLS does not require solutions to be verifiable in polynomial time because, as we show below, verifying membership in the BE core is hard. In \Cref{sec:upper} we give a refinement of the problem whose solutions can be verified in polynomial time and which is CLS-complete under either convention. Since every strictly positive PF allocation is in the BE core, \Cref{thm:pf} asks for a stronger guarantee. As $\mathrm{CLS}=\mathrm{PPAD}\cap\mathrm{PLS}$ by the result of \citet{FGHS23}, membership of this stronger problem in CLS would imply $\mathrm{PLS}\subseteq\mathrm{PPAD}$.

\paragraph{Contrast with private chores.} For divisible private chores and equal entitlements, an allocation in the core can be computed in strongly polynomial time~\citep{Divisible26}. One might attribute the difference to externalities, since a coalition dividing private chores imposes no cost on outsiders. This is not the reason. Let the \emph{zero-externality core} be the relaxation of the BE core that considers only deviations imposing zero cost on outsiders. Private chores with positive costs can be modeled as public bads by treating each assignment of the chores to the agents as an alternative, and on such instances the zero-externality core is exactly the core for private chores~\citep{CEPS26}. Yet on axes-cutting instances of public bads, computing an allocation in the zero-externality core remains CLS-complete, even with equal entitlements (\Cref{cor:zero}). In fact, we prove the hardness in \Cref{thm:be} by showing that it suffices to protect coalitions of exactly half the agents against such deviations. What distinguishes private chores is the structure of their cost vectors. Each chore is assigned independently of the others, so the set of feasible cost vectors is a Minkowski sum with one simplex for each chore, whereas the alternatives for public bads can have arbitrary cost vectors. The difference does not come from the size of the input either, since modeling $m$ private chores as public bads can require $n^m$ alternatives, whereas the algorithm for private chores takes time polynomial in the description of the chores. With unequal entitlements, computing an allocation in the core for private chores is itself CLS-complete~\citep{Divisible26}.

\begin{theorem}[Completion core]\label{thm:completion}
A rational allocation in the completion core can be computed in strongly polynomial time.
\end{theorem}

This result does not require the instance to be axes-cutting. The algorithm applies the strongly polynomial algorithm of \citet{PublicCore26} for the core of divisible public goods to each agent's savings relative to her worst alternative.

\begin{theorem}[Verifying core membership]\label{thm:verification}
Deciding whether a given rational allocation is in the BE core is strongly coNP-complete, even on axes-cutting instances. Deciding whether it is in the completion core is strongly coNP-complete in general and can be done in strongly polynomial time on axes-cutting instances.
\end{theorem}

Both hardness results hold even when the given allocation is Pareto optimal and uses a single alternative. For the BE core, the given allocation can additionally be required to belong to the zero-externality core. Verifying membership in the zero-externality core is also strongly coNP-complete on axes-cutting instances (\Cref{prop:zero-check}). \Cref{tab:results} summarizes our results.

\begin{table}[!htbp]
\centering\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Guarantee & Instances & Computing & Verifying\\
\midrule
Strictly positive PF & Axes-cutting & PLS-complete$^{*}$ & Strongly poly.\\
BE core & Axes-cutting & CLS-complete & Strongly coNP-complete\\
Completion core & Axes-cutting & Strongly poly. & Strongly poly.\\
Completion core & All & Strongly poly. & Strongly coNP-complete\\
\bottomrule
\end{tabular*}
\caption{Computing a rational allocation with a given guarantee, and verifying the guarantee for a given rational allocation. A star indicates that the result also holds if the probabilities may be algebraic. The algorithms and membership results allow arbitrary entitlements, and the hardness results hold for equal entitlements.}\label{tab:results}
\end{table}

\subsection{Our Techniques}\label{sec:techniques}
\paragraph{Local search over weights.}
On axes-cutting instances, strictly positive PF allocations correspond to the stationary points of a concave function, a weighted sum of logarithms, on a polyhedron of agent weights. Moving from a vertex of this polyhedron to one that minimizes the linearization of the function at the current vertex gives a finite local search. We show that its potential can be represented by polynomially many bits even when the entitlements are encoded in binary, which gives membership in PLS.

\paragraph{Forcing rational solutions to encode cuts.}
For PLS-hardness, we reduce from local Max-Cut and encode a cut as a corner of a box. The difficulty is that a point in the interior of a face may also be stationary. We use two features of the logarithmic objective. First, we can perturb the constants in its affine factors to prescribe residues modulo a prime, with arbitrarily little effect on the derivatives over the reals. An arithmetic lemma then forces every rational stationary point onto a dyadic grid. Second, by giving different coordinates different mesh sizes, we force every stationary grid point to be a corner. The weight of the corresponding cut cannot be increased by moving one vertex.

\paragraph{Forcing algebraic solutions to encode cuts or be long.}
An algebraic stationary point may lie strictly between grid points. We make this expensive to write down. We use several copies of the construction for the same graph, associate a different prime with each copy, and choose the constants such that this prime divides the degree of a particular algebraic number whenever the copy is off the grid. Unless some copy encodes a locally optimal cut, the degree of this number is thus exponential in the number of vertices. A large degree of the field generated by all probabilities would not suffice, since each probability has its own polynomial. We therefore add an agent whose axis receives a probability that determines this number through an invertible rational affine map. The polynomial representing this single probability then has exponential degree, and decoding can afford to enumerate all cuts. The idea of combining independent instances through an additional component appears in the work of \citet{EY08}, who use one additional position to combine the values of independent stochastic games. \citet{HKLMT11} use it to construct stochastic games whose value has exponential degree, based on irreducibility theorems. Our argument via residue degrees instead applies to every stationary point that is off the grid in all copies, none of which we know in advance.

\paragraph{From approximate stationarity to an exact core allocation.}
An approximate stationary point can be close to an irrational solution. Instead of recovering an exact stationary point, we keep the face of the weight polyhedron on which the approximation lies, and round the allocation on the alternatives that are tight on this face, choosing the common denominator together with the numerators. For any one coalition, the remaining error is too small to have the same strict sign at every vertex of the face. Interpolating between vertices gives a weight vector certifying that the coalition cannot block at any level of externality. Different coalitions may need different weights to certify the same allocation.

\paragraph{Hardness from zero-externality deviations.}
We reduce from computing a stationary point of a quadratic function on a box. Coalitions are discrete, but their deviations must detect violations of a continuous first-order condition to exponentially high accuracy. We replace each agent by a constant number of copies and consider coalitions containing different numbers of the copies with the highest costs. Protecting these coalitions bounds the minima of several linear objectives on a weight polyhedron. We encode each variable at a sequence of geometrically decreasing scales. Changing the numbers of copies at two consecutive scales cancels the leading part of the slope of a linear objective, and summing the remaining errors over the scales recovers an accurate stationary point.

\paragraph{Verification.}
For the BE core, we reduce from 3-SAT and design the face of weights supporting the given allocation so that a coalition can block exactly when it encodes a satisfying assignment. For the zero-externality core, we reduce from three-dimensional matching. For the completion core, subtracting valuations from a constant transfers the hardness of verifying the core for divisible public goods~\citep{PublicCore26}. On axes-cutting instances, every proper coalition can avoid all cost to its members, and it suffices to check at most $n^2$ coalitions together with Pareto optimality.

\subsection{Our Contributions}\label{sec:contributions}
The notions we study and their existence on axes-cutting instances are due to \citet{MV05} and \citet{CEPS26}. For equal entitlements, \citet{CEPS26} also formulate the optimization problem over weights that we use for PF, following \citet{CKMN24}, and introduce the transformation to savings that we use for the completion core. The local search step is a vertex version of the greedy Frank--Wolfe step of \citet{CKMN24}. Our contributions to membership in PLS are the bound on the potential for arbitrary entitlements and the resulting rational solution. For the BE core, our rounding step follows \citet{PublicCore26}, who use simultaneous Diophantine approximation to obtain an exact core allocation of public goods. In their setting, a threshold depending on the denominator certifies the core through a single weight vector. Our certificate instead uses a different weight vector for each coalition and starts from an approximate stationary point of a nonconvex problem. All hardness reductions for computing allocations are new, as are the main ideas on which they rest, namely the arithmetic lemma for rational stationary points, the use of residue degrees to force long algebraic solutions, and the cancellation across scales. For PF, we use the tent-map representation of the square function~\citep{Yar17}. \citet{BHH22} use a linear relaxation of this representation and show that it is tight under a suitable objective, by an argument similar to ours. For the BE core, we use a flow network of \citet{DS18}, through which \citet{KMN26} represent the square function by a linear program over potentials. By passing to the complements of the potentials, we obtain constraints that correspond to alternatives with nonnegative costs. The hardness proof of \citet{Divisible26} for the core of private chores with unequal entitlements also replaces agents by copies and considers coalitions holding exactly half the total entitlement. It uses copies with geometrically decreasing entitlements, whereas we use a constant number of copies with equal entitlements. For verifying the zero-externality core, we reduce from three-dimensional matching as \citet{MMT26} do for the weak core of linear production games, with a different construction of the costs.

\subsection{Related Work}\label{sec:related}
\paragraph{Public bads.}
\citet{MV05} study the Nash rationing problem, in which a cost vector must be chosen from a convex set, and introduce the axes-cutting condition. \citet{CEPS26} observe that their solution corresponds to strictly positive PF allocations. \citet{TZ26} define Lindahl equilibria for public bads and show that the resulting allocations are weakly Pareto optimal. \citet{CEPS26} show that these allocations need not be Pareto optimal, and propose a stronger notion whose allocations are. \citet{CEPS26} also suggest enumerating supports to approximate the cost vectors of all PF allocations in exponential time. Their approximation of zero-respecting Lindahl equilibria on axes-cutting instances uses the greedy Frank--Wolfe method of \citet{CKMN24}.

\paragraph{Public goods.}
For divisible public goods with linear utilities, the allocations maximizing Nash welfare weighted by the budgets are Lindahl equilibrium allocations and belong to the core~\citep{KP26}. They can be irrational~\citep{AACKLP23,KP26}, but a rational core allocation can be computed in strongly polynomial time, whereas verifying core membership is strongly coNP-complete~\citep{PublicCore26}. Hardness of verification for the weak core, in which every member of a blocking coalition must gain strictly, is due to \citet{MMT25,MMT26}.

\paragraph{Private chores.}
\citet{BMSY17} characterize competitive equilibria with equal incomes (CEEI) for divisible chores as the allocations whose cost vectors are strictly positive, Pareto optimal, and critical points of the Nash product of costs over the feasible cost vectors. When private chores are modeled as public bads, CEEI allocations correspond to strictly positive PF allocations~\citep{CEPS26}. Computing a competitive equilibrium for chores belongs to CLS for arbitrary entitlements~\citep{CGMM21,CGMM22}. It is CLS-hard for unequal entitlements~\citep{LMTYZ26,KMN26}, and \citet{Divisible26} proves hardness for CEEI. The correspondence of \citet{CEPS26} does not directly transfer this hardness to public bads, since it uses an exponential number of alternatives. Conversely, our hardness proof for \Cref{thm:pf} does not apply to private chores, since the instances we construct do not come from them. An allocation that is envy-free, Pareto optimal and in the core can be computed in strongly polynomial time for equal entitlements, and verifying core membership is strongly coNP-complete~\citep{Divisible26}.

\paragraph{Private goods and indivisible items.}
For divisible private goods, a CEEI can be computed in strongly polynomial time~\citep{Orl10}. For indivisible items, the analogous goal is an allocation that is envy-free up to one item and fractionally Pareto optimal. Such an allocation can be computed in strongly polynomial time for goods~\citep{Goods26}, whereas for chores the problem is PPAD-complete~\citep{ChoresPPAD26}.

\paragraph{Local search.}
\citet{JPY88} introduced PLS and \citet{DP11} introduced CLS. Our hardness results start from local Max-Cut, which \citet{SY91} proved PLS-complete, and from computing a stationary point of a quadratic function on a box, which \citet{FGHS24} proved CLS-complete.

\section{Model and Preliminaries}\label{sec:model}

\subsection{Allocations and Fairness}\label{sec:fairness}
There is a set $N=[n]$ of agents and a set $A=[m]$ of alternatives, which are listed explicitly. Agent $i$ has a nonnegative rational cost $c_{ia}$ for each alternative $a$. Let $C$ be the $n\times m$ matrix of costs and let $c^a\in\Q_{\ge0}^n$ be its column for alternative $a$. We say that $a$ \emph{charges} agent $i$ if $c_{ia}>0$. As in \citet{CEPS26}, every alternative charges at least one agent, and every agent has at least two distinct costs. An instance is \emph{axes-cutting}~\citep{MV05} if for each agent $i$ there is an alternative that charges only $i$, which we call an \emph{axis} of $i$.

Write $\Delta_m=\{x\in\R_{\ge0}^m:\one^\top x=1\}$. An \emph{allocation} is a point $x\in\Delta_m$, and it gives agent $i$ the cost $c_i(x)=\sum_{a\in A}c_{ia}x_a$. We usually write $z=Cx$ for its cost vector, so that $z_i=c_i(x)$. The set of feasible cost vectors is $\mathcal C=\{Cx:x\in\Delta_m\}$. An allocation is \emph{strictly positive} if $z_i>0$ for every $i$; some alternatives may still receive $x_a=0$. It is \emph{Pareto optimal} (PO) if no allocation $y$ satisfies $c_i(y)\le c_i(x)$ for all $i$ with at least one strict inequality. We use $e_i$ for the $i$th unit vector and $\one_S$ for the incidence vector of $S\subseteq N$.

Agent $i$ has a positive rational entitlement $B_i$. As for private chores~\citep{Divisible26}, we set $b_i=B_i/\sum_k B_k$ and $b(S)=\sum_{i\in S}b_i$, with $b_i=1/n$ for equal entitlements. The shares $b_i$ play the role of the budget shares of voters in the case of public goods~\citep{PublicCore26}. Unless specified otherwise, entitlements are arbitrary. For equal entitlements, the following definitions are those of \citet{CEPS26}.

\begin{definition}[Proportional fairness]\label{def:pf}
A strictly positive allocation $x$ is \emph{proportionally fair} (PF) if
\begin{equation}\label{eq:pf}
 \sum_{i\in N} b_i\frac{c_i(y)}{c_i(x)}\ge1\qquad\text{for every allocation }y .
\end{equation}
\end{definition}

Since costs are linear, it suffices to check \Cref{eq:pf} when $y$ is a single alternative. For a rational allocation, verification therefore takes $O(nm)$ arithmetic operations and comparisons on numbers of polynomial bit length. \citet{CEPS26} extend the definition to allocations with zero costs using the conventions $0/0=1$ and $t/0=+\infty$ for $t>0$. Without strict positivity, computing a PF allocation of an axes-cutting instance is immediate, since one can select a cheapest axis of a fixed agent.

\begin{definition}[Bounded-externality core]\label{def:be}
A nonempty coalition $S\subseteq N$ \emph{blocks} an allocation $x$ \emph{at externality} $\alpha\ge0$ if some allocation $y$ satisfies
\begin{equation}\label{eq:be}
 c_i(y)\le \frac{1-(1-b(S))\alpha}{b(S)}\,c_i(x)\quad(i\in S),\qquad
 c_i(y)\le \alpha\, c_i(x)\quad(i\notin S),
\end{equation}
and at least one of the inequalities for $i\in S$ is strict. The \emph{bounded-externality core} (BE core) consists of the allocations that no coalition blocks at any externality. The \emph{zero-externality core} consists of the allocations that no coalition blocks at externality $\alpha=0$.
\end{definition}

At $\alpha=0$, the coalition imposes no cost on outsiders and scales down the costs of its members by $b(S)$, as in the core for private chores. Taking $S=N$ shows that both cores contain only PO allocations. Both contain only strictly positive allocations. Indeed, if some agents have zero cost, the remaining agents form a nonempty proper coalition $S$, which blocks at $\alpha=0$ with $y=x$, since $1/b(S)>1$.

For a strictly positive allocation, allowing the strict inequality in \Cref{eq:be} to be for an agent outside $S$ does not change the BE core. If $y$ satisfies \Cref{eq:be} with strictness only outside $S$, then the complement of $S$ blocks through $y$ at the externality $(1-(1-b(S))\alpha)/b(S)$, which is nonnegative since costs are. This exchanges the two multipliers.

\begin{definition}[Completion core]\label{def:completion}
Let $c_i^{\max}=\max_{a\in A}c_{ia}$. An allocation $x$ is in the \emph{completion core} if there are no nonempty coalition $S\subseteq N$ and allocation $y$ such that
\begin{equation}\label{eq:completion}
 b(S)\,c_i(y)+(1-b(S))\,c_i^{\max}\le c_i(x)\qquad(i\in S)
\end{equation}
and at least one inequality is strict.
\end{definition}

\paragraph{Relations between the notions.}
On axes-cutting instances with equal entitlements,
\[
 \text{strictly positive PF}\ \Longrightarrow\
 \text{BE core}\ \Longrightarrow\
 \text{zero-externality core}\ \Longrightarrow\
 \text{completion core}.
\]
\citet{CEPS26} prove the first implication and show that strictly positive PF allocations are in the completion core. The first implication holds since the two multipliers in \Cref{eq:be} have weighted average one, so a block would violate \Cref{eq:pf}, and this argument applies to arbitrary entitlements. The second holds by definition. For the third, we follow the argument of \citet{CEPS26} for strictly positive PF allocations, which only needs that $x$ is PO and that no single agent blocks at externality zero. Let $x$ be in the zero-externality core and let $\ell_i$ be the least cost of agent $i$ for an axis of $i$. Since the coalition $\{i\}$ does not block, $c_i(x)\le b_i\ell_i\le c_i^{\max}/n$. For every proper coalition, the left side of \Cref{eq:completion} is at least $c_i^{\max}/n$ for every member, so no inequality can be strict. The grand coalition does not block because $x$ is PO.

\subsection{Agent Weights}\label{sec:weights}
On an axes-cutting instance, consider the \emph{weight polyhedron} and, for an allocation $x$, its \emph{supporting face}
\[
 \mathcal W=\{w\in\R^n_{\ge0}:C^\top w\ge\one\},\qquad
 \mathcal F_x=\{w\in \mathcal W:w^\top Cx=1\}.
\]
We call the elements of $\mathcal W$ \emph{weights}. Weights give every alternative a weighted cost of at least one. Those in $\mathcal F_x$ give every alternative in $\supp(x)$ a weighted cost of exactly one, so $x$ minimizes the weighted cost over all allocations. Let $\ell_i$ again be the least cost of agent $i$ for an axis of $i$. Every $w\in\mathcal W$ satisfies $w_i\ge1/\ell_i>0$. The set $\mathcal F_x$ may be empty, and it is bounded if $x$ is strictly positive.

\begin{lemma}[Stationary weights]\label{lem:stationary}
If $x$ is a strictly positive PF allocation with cost vector $z$, then $w_i=b_i/z_i$ is a stationary point for minimizing $F(w)=\sum_i b_i\log w_i$ over $\mathcal W$. Conversely, for every stationary point $w$ there is a strictly positive PF allocation with costs $z_i=b_i/w_i$. Both transformations take polynomial time when the given allocation or stationary point is rational.
\end{lemma}
\begin{proof}
Stationarity means that $\nabla F(w)\cdot(v-w)\ge0$ for all $v\in \mathcal W$. If $x$ is PF, then \Cref{eq:pf} gives $w\in \mathcal W$. Moreover, $\nabla F(w)=z$ and $w\cdot z=1$, while $v\cdot z=\sum_a x_a\,v\cdot c^a\ge1$ for every $v\in \mathcal W$. Conversely, at a stationary point $w$, linear programming duality gives
\[
 1=\min_{v\in \mathcal W}\sum_i \frac{b_i}{w_i}v_i
  =\max\left\{\one^\top x:x\ge0,\ Cx\le (b_i/w_i)_i\right\}.
\]
Let $x$ be an optimal solution of the maximization problem. Since $w>0$ is optimal for the minimization problem, complementary slackness gives $Cx=(b_i/w_i)_i$. Thus $x$ is a strictly positive allocation, and \Cref{eq:pf} for a single alternative $a$ is the constraint $w\cdot c^a\ge1$. For rational $w$, computing $x$ requires solving one rational linear program.
\end{proof}

For equal entitlements, this optimization problem is due to \citet{CEPS26}. The weights in \Cref{lem:stationary} are the analog of the Nash weights for public goods~\citep{PublicCore26}. In the corresponding zero-respecting Lindahl equilibrium, agent $i$ has the personalized price $w_ic_{ia}$ for alternative $a$. The value of $x$ at her prices is $w_iz_i=b_i$. As in the definition of \citet{CEPS26}, the personalized prices for every alternative sum to at least one, with equality for the alternatives in $\supp(x)$. If $x$ is rational, so are these prices.

For the BE core, a coalition's deviations at all externalities can be described by a single line. For a vector $d\in\R^n$ with $\sum_i b_id_i=0$, consider the cost bounds $z_i(1+t d_i)$ for all real $t$ such that $\one+td\ge0$. We say that the direction $d$ is \emph{protected} at $z$ if for no such $t$ does a feasible cost vector satisfy all $n$ bounds with at least one strict inequality.

\begin{lemma}[One weight vector per direction]\label{lem:line}
Let $z=Cx>0$. A direction $d$ is protected at $z$ if and only if
\begin{equation}\label{eq:direction}
 \text{some } w\in \mathcal F_x\text{ satisfies }\sum_i d_i w_i z_i=0.
\end{equation}
\end{lemma}
\begin{proof}
Given such weights, every vector of bounds on the line has weighted cost $\sum_iw_iz_i=1$. Every feasible cost vector has weighted cost at least one, and $w>0$, so $d$ is protected. Conversely, suppose that $d$ is protected, put $v=(d_i z_i)_i$, and consider the polyhedral cone
\[
 \mathcal K=\operatorname{cone}\{c^a-z:a\in A\}+\operatorname{span}\{v\}.
\]
If $\mathcal K$ contained a nonzero vector with no positive coordinate, we could write it as $\lambda(y-z)-t v$ with $\lambda\ge0$ and $y\in\mathcal C$. For sufficiently small $s>0$, the feasible vector $(1-s\lambda)z+s\lambda y$ would then satisfy the bounds $z+st v$, whose coordinates are positive, with at least one strict inequality. Hence the closed cone $\mathcal K$ is disjoint from the compact set $-\Delta_n$. Strict separation gives $w>0$ that is nonnegative on $\mathcal K$. It is orthogonal to $v$ and satisfies $w\cdot c^a\ge w\cdot z$ for all $a$. Dividing $w$ by $w\cdot z>0$ gives weights in $\mathcal F_x$ satisfying \Cref{eq:direction}.
\end{proof}

For $d=\one_S-b(S)\one$ and $t=(1-\alpha)/b(S)$, the bounds are exactly those in \Cref{eq:be}. Thus a strictly positive allocation is in the BE core if and only if, for every coalition $S$, some $w\in\mathcal F_x$ satisfies $\sum_{i\in S}w_iz_i=b(S)$. A PF allocation has a single weight vector that satisfies this for all coalitions simultaneously.

\subsection{Computational Model}\label{sec:conventions}
All inputs are rational and encoded in binary. Unless specified otherwise, outputs are also rational and encoded in binary. The definitions above quantify over real allocations. By \emph{strongly polynomial time} we mean a number of arithmetic operations and comparisons polynomial in $n$ and $m$, on numbers of bit length polynomial in the input length.

In the algebraic version of \Cref{thm:pf}, each probability is a real algebraic number, given by a nonzero univariate integer polynomial and a closed interval with rational endpoints that contains exactly one of its real roots. All coefficients up to the degree of the polynomial are listed in binary, including zeros. The polynomial need not be minimal, and each probability has its own polynomial. For example, we can represent a rational number $a/b$ with $b>0$ by the polynomial $bT-a$ and the interval $[a/b-1,a/b+1]$. We do not consider more succinct representations, such as arithmetic circuits, or the complexity of verifying PF for algebraic probabilities.

Each of our search problems asks for a solution whose encoding length is at most a fixed polynomial in the input length. Any polynomial that is large enough for the rational solutions in \Cref{sec:pls,sec:rounding} can be used. A reduction between total search problems maps instances to instances in polynomial time and converts, also in polynomial time, \emph{every} solution of the resulting instance to a solution of the original one. Our hardness proofs apply to every solution in the given representation, regardless of its length, and decoding takes time polynomial in the lengths of the instance and the solution.

\section{Computing Proportionally Fair Allocations}\label{sec:pls}
This section proves \Cref{thm:pf} for rational outputs, and membership in PLS for algebraic outputs. \Cref{sec:vertex} proves membership by a local search that returns a rational solution of polynomial bit length. \Cref{sec:residue,sec:cut,sec:lift,sec:decode-pf} prove hardness for rational outputs by a reduction from local Max-Cut. \Cref{sec:algebraic} extends the hardness to algebraic outputs.

\subsection{Membership in PLS}\label{sec:vertex}
The states of the local search are the vertices of the weight polyhedron $\mathcal W$. We obtain an initial vertex by minimizing the sum of the coordinates over $\mathcal W$. From a vertex $w$, we compute an optimal vertex $v$ of
\begin{equation}\label{eq:vertex}
 \min_{v\in \mathcal W}\sum_i b_i v_i/w_i .
\end{equation}
The minimum is attained at a vertex, since the objective coefficients are positive and $\mathcal W\subseteq\R^n_{\ge0}$. We break ties lexicographically by solving successive linear programs. The minimum is at most one, since $w$ itself is feasible. If it equals one, then $w$ is a stationary point of the function $F(w)=\sum_i b_i\log w_i$ of \Cref{lem:stationary}, and we return the allocation from \Cref{lem:stationary}. Otherwise the minimum is $1-\Delta$ for some $\Delta>0$. Concavity of the logarithm gives
\[
 F(v)-F(w)=\sum_i b_i\log(v_i/w_i)\le \sum_i b_i(v_i/w_i-1)=-\Delta .
\]
Thus every step strictly decreases $F$. This is a vertex version of the greedy Frank--Wolfe step of \citet{CKMN24}, which \citet{CEPS26} apply to public bads.

Membership in PLS requires a potential that is an integer of polynomial bit length. For equal entitlements, one can derive such a potential from the product of the coordinates. For entitlements encoded in binary, raising the coordinates to integer powers proportional to the entitlements could produce numbers of exponential bit length. We instead discretize $F$ itself.

Clear denominators in each constraint defining $\mathcal W$, and let $U\ge1$ be an integer bounding the absolute values of all resulting coefficients and right sides. Put $J=n!U^n$. By Cramer's rule each coordinate of each vertex has a numerator and a denominator of at most $J$, and it is positive. Let $H$ be a common denominator of the $b_i$. Taking a common denominator in \Cref{eq:vertex} shows that every positive improvement $\Delta$ is at least $\xi=1/(HJ^{2n})$. Let $\widetilde F(w)$ be an approximation of $F(w)$ with absolute error at most $\xi/8$, and let $T=2+\lceil\log_2 J\rceil$. The nonnegative integer
\[
 \left\lfloor 2\big(T+\widetilde F(w)\big)/\xi\right\rfloor
\]
has polynomial bit length and strictly decreases on every improving step. To approximate the logarithm of a positive rational, we scale the rational into $[1,2]$ by a power of two. On this interval we use $\log x=2\sum_{k\ge0}u^{2k+1}/(2k+1)$, where $u=(x-1)/(x+1)\le1/3$. Polynomially many terms suffice, also for approximating the multiple of $\log 2$ from scaling.

One can recognize a vertex by its feasibility and the rank of its tight constraints. Thus initialization, improvement and potential evaluation are polynomial-time operations. A local optimum gives a solution by \Cref{lem:stationary}. Applying the determinant bound to the dual linear program shows that an optimal vertex of that program, which gives the allocation, has polynomial bit length. This proves membership in PLS and the existence of a rational solution of polynomial bit length.

\begin{example}[An irrational solution alongside a rational one]\label{ex:irrational}
Consider three agents with equal entitlements, the axes $e_1,e_2,e_3$, and two further alternatives with cost vectors
\[
 p=(1,1,1)/10,\qquad q=(2,3,1/3)/10.
\]
The first of these alternatives alone is a PF allocation. Now consider the cost vector $z(t)=(1-t)p+tq$ for $0<t<1$. If it is the cost vector of a PF allocation supported on the two alternatives, both must attain equality in \Cref{eq:pf}. Subtracting the two equalities gives
\[
 \frac1{1+t}+\frac2{1+2t}-\frac2{3-2t}=0.
\]
Conversely, if the left sides of \Cref{eq:pf} for the two alternatives are equal, both equal one, since their average weighted by $1-t$ and $t$ is one. The unique solution in $(0,1)$ is $t=\sqrt{7/12}$. At this point every agent has cost below $1/3$, so the axes satisfy \Cref{eq:pf} as well. Thus the same instance has a rational PF allocation and a strictly positive PF allocation with irrational costs.
\end{example}

\subsection{Excluding Rational Stationary Points}\label{sec:residue}
For hardness, we reduce from local Max-Cut, which is PLS-complete~\citep{SY91}. Given an undirected loopless graph with positive integer edge weights, find a cut whose weight cannot be increased by moving one vertex. We construct an axes-cutting instance through its weight polyhedron $\mathcal W$, which has one coordinate for each agent. All entitlements are equal, so by \Cref{lem:stationary} the task is to find a stationary point for minimizing the sum of the logarithms of the weights over $\mathcal W$.

The construction represents a graph vertex by a real variable in $[0,1]$. Within each cell of a dyadic grid the objective will be a sum of logarithms of affine factors. In this subsection, we show how to choose the constant terms of these factors so that the gradient cannot vanish at a rational point in the interior of a cell of positive dimension.

Fix a prime $p$. For a nonzero rational $q$, let the \emph{valuation} $\nu(q)$ be the exponent of $p$ in the numerator of $q$ minus that in the denominator, and set $\nu(0)=+\infty$. A rational of nonnegative valuation can be reduced modulo $p$, since $p$ does not divide its denominator in lowest terms. A rational of valuation zero is called a \emph{unit}. In \Cref{lem:residue}, the index $g$ ranges over groups of affine factors, and $r$ over nonzero residues modulo $p$.

\begin{lemma}[Excluding rational zeros]\label{lem:residue}
Let $A_g$ be nonzero integer row vectors in dimension $d\ge1$, indexed by $g$ in a nonempty set of fewer than $p$ groups, where $p\ge5$ is prime. Assume every subfamily has the same rank over $\mathbb Q$ and modulo $p$. Give each group a distinct integer $s_g$. For each $r=1,\ldots,p-1$ choose a rational $\beta_{gr}$ satisfying
\[
                 \nu(\beta_{gr})=s_g,\qquad p^{-s_g}\beta_{gr}\equiv r\pmod p .
\]
Use multiplicities $m_1=3$ and $m_r=1$ otherwise. In particular the three occurrences at residue one are identical. Then the vector equation
\begin{equation}\label{eq:residues}
               \sum_{g,r} \frac{m_r A_g}{\beta_{gr}+A_g x}=0
\end{equation}
has no solution $x\in\mathbb Q^d$ at which all denominators are nonzero.
\end{lemma}
\begin{proof}
Suppose that $x$ is a solution. Put $a_g=A_gx$ and let $h$ be the largest valuation of a denominator in \Cref{eq:residues}. Multiply by $p^h$ and reduce modulo $p$. Only the terms of valuation $h$ in the denominators survive. Call the groups containing such terms \emph{active}. For any integer $q$ such that $\nu(a_g)\ge q$ for every active group, there exists a vector $D$ over the residue field with
\[
           A_gD\equiv p^{-q}a_g\pmod p\qquad(g\text{ active}).
\]
Indeed, before reduction the right side is the image of $p^{-q}x$ under the matrix with rows $A_g$ for active $g$. Since this matrix has the same rank over $\mathbb Q$ and modulo $p$, it has a square nonsingular submatrix of full rank whose determinant is a unit. Solving on this submatrix and setting the other variables to zero gives a solution whose coordinates have nonnegative valuation. It satisfies all rows, since the remaining rows are linear combinations of the chosen ones.

\emph{Case 1. Some active group has a cancellation.} If $\nu(a_g)=s_g$, exactly one residue cancels the leading term, producing a denominator of valuation strictly greater than $s_g$. For an active group of this kind only that residue survives. Among such active groups choose the one with least $s_g$, say $g_0$. Every other active group has $\nu(a_g)>s_{g_0}$, since any group with no cancellation has $s_g\ge h$ and $\nu(a_g)\ge h$. Take $q=s_{g_0}$ and take the inner product of the reduced equation with $D$. Only the term for $g_0$ survives and it is nonzero, since its multiplicity is one or three. This is impossible.

\emph{Case 2. No active group has a cancellation.} Every active group has either $\nu(a_g)=h<s_g$ or $s_g=h<\nu(a_g)$. Take $q=h$ and take the inner product with $D$. Each group of the first kind contributes $\sum_r m_r=p+1\equiv1$. A group of the second kind contributes zero. There are fewer than $p$ groups, so none can be of the first kind. Since the $s_g$ are distinct, there is exactly one active group. It contributes $A_g\sum_r m_r/r$ to the reduced equation. Since inversion permutes the nonzero residues, whose sum is zero, this equals $2A_g$ modulo $p$. It is nonzero, since the rank assumption ensures that $A_g$ is nonzero modulo $p$. This is a contradiction.
\end{proof}

The rows used below are signed powers of two times unit vectors, or $\pm(e_i-e_j)$. Every subfamily has the same rank over every field of odd characteristic and over the rationals. Its kernel imposes equality on the endpoints of some edges and zeros on specified coordinates. The kernel dimension is the number of connected components without a zero constraint.

\paragraph{Choosing the constants.}
For each group let $a>0$ denote its real slope scale, rational and at most one. We will need $p+1$ positive constants $\beta$ within $\epsilon^5$ of one such that $\beta/a$ has the above prescribed leading residues at $s_g=-g$, numbering groups from one. Choose $D_0\equiv1\pmod p$ greater than $2p/\epsilon^5$. Take
\[
              \beta=a p^{-g} u/D_0,\quad
       u\equiv r\pmod p,\qquad |u-p^gD_0/a|\le p .
\]
Use three identical copies for $r=1$. Take the smallest such $D_0$ and a closest congruent integer $u$. Then $|\beta-1|\le a p^{1-g}/D_0<\epsilon^5$. The bit lengths are polynomial in the group count and the bit lengths of $p,a,\epsilon$. Adding any rational number integral at $p$ to $\beta/a$ preserves its leading residue. In particular any choice of a dyadic knot as a fixed coordinate, or any integer intercept of a tent branch, is harmless.

\subsection{Encoding the Cut Objective}\label{sec:cut}
In this reduction, $n$ denotes the number of vertices of the graph, $\omega_{ij}$ denotes the weight of the edge $ij\in E$, with $\omega_{ij}=0$ for nonedges, and $x_i$ is a variable representing vertex $i$. We introduce the agents of the instance, and thus the coordinates of $\mathcal W$, in \Cref{sec:lift}.

\paragraph{Different grid widths.}
Let $W=\sum_{ij\in E} \omega_{ij}$, $d_i=\sum_j \omega_{ij}$, $\Gamma=1024(1+W)$ and $R_i=\Gamma^2+d_i$. Take $k$ the least positive integer such that $2^k\ge 1000 \Gamma^2$. Put $J_i=ik$, $J=kn$ and $J_0=0$. Set
\[
                 t=2^{-100(J+k+1)},\quad \epsilon=t^2.
\]
The number of bits in each of these parameters is polynomial in the graph input length. In particular $J$ is polynomial even for exponentially large weights.

For each vertex $i$ introduce variables $y_{i0}=x_i\in[0,1]$ and $y_{i\ell}\in[0,1]$ for $1\le\ell\le J_i$. Impose
\[
  y_{i\ell}\le T(y_{i,\ell-1}),\qquad T(u)=\min(2u,2-2u).
\]
On this domain define
\begin{equation}\label{eq:quad}
 \begin{split}
 Q(y)={}&- \Gamma^2\sum_i x_i^2-\sum_{ij\in E}\omega_{ij}(x_i-x_j)^2\\
        &+(\Gamma^2+1/3)\sum_i x_i-\sum_i R_i\sum_{\ell=1}^{J_i}4^{-\ell}y_{i\ell}.
 \end{split}
\end{equation}

On the graph where all upper bounds bind, $y_{i\ell}=T^\ell(x_i)$ and
\[
 L_i(x_i)=x_i-\sum_{\ell=1}^{J_i}4^{-\ell}T^\ell(x_i)
\]
is the piecewise linear interpolant of $x_i^2$ on the mesh $2^{-J_i}$. Each refinement lowers the previous interpolant by the midpoint error $4^{-\ell}$ at each new knot and preserves all older knots. This is the tent construction of \citet{Yar17}. \citet{BHH22} study the linear relaxation given by the inequalities $y_{i\ell}\le T(y_{i,\ell-1})$ and show that they bind under a suitable objective, by an argument similar to the one we use for the tent equalities in \Cref{lem:bind-pf}. We obtain
\begin{equation}\label{eq:restricted}
  Q(y)=f(x)+\sum_i R_i\big(L_i(x_i)-x_i^2\big),\qquad
  f(x)=\sum_{ij\in E}\omega_{ij}(2x_ix_j-x_i-x_j)+\tfrac13\sum_i x_i.
\end{equation}

On a cell $[a,a+2^{-J_i}]$, the error $L_i(x_i)-x_i^2$ is $(x_i-a)(a+2^{-J_i}-x_i)$. Thus each one-sided partial derivative of the restricted objective differs from the corresponding partial of $f$ by at most $R_i2^{-J_i}$. On Boolean vectors $f$ is minus the cut weight plus the linear bias. The bias prevents vanishing derivatives at dyadic points while preserving every strictly improving flip.

\paragraph{Affine factors.}
We now approximate the gradient of $Q$ before restricting to the tent graph. As in \Cref{lem:residue}, a \emph{group} consists of $p+1$ affine factors with the same linear part. The list of groups below determines their number independently of $p$. Choose a prime $p\ge5$ greater than this number, of polynomial magnitude by Bertrand's postulate and computable by trial division. Number the groups from one. In each group choose the constants $\beta$ by the rule of \Cref{sec:residue}, using $\epsilon$ above and the indicated scale $a$.

Write $h=(i,\ell)$ for a variable index. Set
\[
        \lambda_0=\epsilon\Gamma,\qquad \lambda_\ell=t^3\,128^{-\ell}
                \quad(\ell\ge1).
\]
For every $y_h$ create two groups, one per sign, with factors
\begin{equation}\label{eq:pairlogs}
                   \beta+\lambda_\ell y_h,\qquad \beta-\lambda_\ell y_h.
\end{equation}
The constants of the two groups are chosen separately. Use scale $a=\lambda_\ell$ in both.

For each edge $ij$ write $\omega_{ij}=\sum D^2$ using its base-four expansion, with each $D$ a power of two, repeated at most three times per digit. For each summand include two groups
\begin{equation}\label{eq:edgelogs}
                  \beta+\epsilon D(x_i-x_j),\qquad \beta-\epsilon D(x_i-x_j).
\end{equation}
Finally, use one group for each of the linear factors
\begin{equation}\label{eq:linearlogs}
         \beta+\epsilon^2(\Gamma^2+1/3)x_i,\qquad
         \beta-\epsilon^2 R_i4^{-\ell}y_{i\ell}\quad(\ell\ge1).
\end{equation}
For \Cref{eq:edgelogs} and \Cref{eq:linearlogs} the scale $a$ is the absolute value of a nonzero coefficient of the form. These are polynomially many groups, all rational.

Write $\mathcal L$ for the multiset of all factors with their prescribed multiplicities. Define
\[
 \Phi(y)=\frac{1}{(p+1)\epsilon^2}\sum_{L\in\mathcal L}\log L(y).
\]
The normalization is common to all terms. It has no effect on stationarity, and no logarithm is evaluated by the reduction.

\begin{lemma}\label{lem:derivative}
On the entire unit box, treating the coordinates of $y$ as independent, we have
\begin{equation}\label{eq:sigma}
              \|\nabla\Phi-\nabla Q\|_\infty\le \sigma=2^{-6J-20}.
\end{equation}
\end{lemma}
\begin{proof}
First set all constants to one. A pair $\log(1+\alpha u)+\log(1-\alpha u)$ has derivative $-2\alpha^2u/(1-\alpha^2u^2)$ in $u$. For $|u|\le1$, $|\alpha|\le1/2$, the error from $-2\alpha^2u$ is at most $4\alpha^4$. At the root and on graph edges these leading terms give the quadratic terms of $Q$. The auxiliary pairs contribute at most $4t^2$ per coordinate after scaling. Each linear log in \Cref{eq:linearlogs} incurs an error at most $8\epsilon^2 \Gamma^4$ after scaling. Changing any constant by at most $\epsilon^5$ changes a normalized derivative by at most $4\epsilon^3$ for that group since its slope is at most one and denominators exceed $1/2$. The sum of the fourth powers of the $D$ on incident edges is at most $W^2$. At most $2W+3$ groups affect a coordinate. Thus $4t^2+40\epsilon^2 \Gamma^4$ bounds the total error, smaller than $\sigma$ by the choices of $t$ and $k$.
\end{proof}

\subsection{Realizing the Factors as Weights}\label{sec:lift}
We next introduce one agent for each factor in $\mathcal L$, including identical copies, so that her weight equals the factor. This step has two requirements. The polyhedron may use only covering inequalities with nonnegative coefficients, and the intended equalities must hold at \emph{every} stationary point.

For each variable index $h=(i,\ell)$ introduce one weight for each factor in \Cref{eq:pairlogs}, and write these weights in shifted units as
\[
       w^+_{h,r}=\beta^+_{h,r}+\lambda_\ell u_{h,r},\qquad
       w^-_{h,r}=\beta^-_{h,r}+\lambda_\ell v_{h,r}.
\]
The index $r$ now labels copies, distinguishing the three occurrences at residue one. Add bounds $u_{h,r}\ge0$, $v_{h,r}\ge-1$. Write $u_h,v_h$ for the respective minima over copies. Add
\begin{equation}\label{eq:tentlift}
 u_h+v_h\ge0,\qquad
 v_{i,\ell}+2u_{i,\ell-1}\ge0,\quad
 v_{i,\ell}+2v_{i,\ell-1}\ge-2\quad(\ell\ge1).
\end{equation}
The first inequality is for every variable, including level zero. A row involving minima abbreviates all choices of copies, so it stands for at most $(p+1)^2$ rows.

For each factor of \Cref{eq:edgelogs} or \Cref{eq:linearlogs} write its desired value $\beta+\sum_h l_h y_h$, where all nonzero $|l_h|$ equal its scale $a$. Introduce a weight $U$ for it and require
\begin{equation}\label{eq:coverlift}
     U\ge \beta-3a,\qquad
     U+\sum_{l_h>0} l_h v_h+\sum_{l_h<0}(-l_h)u_h\ge \beta .
\end{equation}
Again expand all choices of the one or two copies. After substituting the shifted coordinates every inequality has nonnegative coefficients in the weights and a strictly positive right side. For \Cref{eq:tentlift} this follows from $\beta^\pm/\lambda_\ell>10$, and in \Cref{eq:coverlift} the shift only increases the right side of the second inequality. The lower bounds on individual weights give an axis for each agent. Dividing each inequality by its positive right side gives the cost vector of an alternative. Each alternative charges at most three agents.

\begin{lemma}\label{lem:bind-pf}
At every stationary point the copies of each shifted coordinate agree, $u_h=-v_h=y_h$, and $y_{i\ell}=T^\ell(x_i)$ where $x_i=y_{i0}$. All weights equal the corresponding affine factors at $y$, and $y$ is stationary for $\Phi$ on the polytope given by the box and the tent inequalities.
\end{lemma}
\begin{proof}
\emph{Bounds on weights.} Since all partial derivatives of the sum of logarithms are positive, no single weight can be lowered while the others are fixed. Thus all copies of each $u_h$ agree, and likewise for $v_h$, since a copy above its minimum can be reduced. Each $U$ equals the larger lower bound in \Cref{eq:coverlift}. Also $u_h,v_h\le4$. If a common coordinate exceeds four, lower all its copies slightly. Its rows in \Cref{eq:tentlift} are slack since every other variable is at least $-1$, and in \Cref{eq:coverlift} the floor $\beta-3a$ then suffices. Accordingly every weight lies between $0.9$ and $1.1$. On the intended graph $u_h=y_h,\ v_h=-y_h$, the floor in \Cref{eq:coverlift} is slack and the desired value is feasible.

\emph{Pair equalities.} Suppose $u_h+v_h>0$. If $u_h>0$, decrease all its copies by a small $\tau>0$. Otherwise $v_h>0$ and we decrease all its copies. In the latter case its own incoming tent rows are slack because the parent satisfies $u\ge0,v\ge-1$. The pair row and individual bounds remain feasible for sufficiently small $\tau$.

If $h=(i,\ell)$ has a child $(i,\ell+1)$, increase all copies of $v_{i,\ell+1}$ by $2\tau$. This restores its two tent inequalities and can only help subsequent rows. For each affected group in \Cref{eq:coverlift} increase all $U$ copies by $|l_h|\tau$. This gives a feasible direction. All changes here are in the shifted coordinates, except for the changes in $U$. The sum of these coefficient magnitudes over affected groups is at most $\lambda_\ell/16$. Indeed at a root the sum is bounded by
\[
      2\epsilon\sum_{j,D}D+\epsilon^2(\Gamma^2+1/3)
        \le 2\epsilon W+2\epsilon^2 \Gamma^2\le \epsilon \Gamma/16,
\]
where the sum ranges over incident decompositions. For a nonroot it is $\epsilon^2 R_i4^{-\ell}\le\lambda_\ell(2t \Gamma^2 32^{J})<\lambda_\ell/16$. The child width is at most $\lambda_\ell/128$. By the weight bounds, after division by $(p+1)\tau$ the directional derivative is at most
\[
       -\lambda_\ell/1.1+
       (2\lambda_\ell/128+\lambda_\ell/16)/0.9<0 ,
\]
contradicting stationarity. Thus $u_h=-v_h=y_h$ everywhere. The rows of \Cref{eq:tentlift} are the intended box and tent constraints, and \Cref{eq:coverlift} is tight at the intended affine values. Conversely, substituting $u_h=y_h$, $v_h=-y_h$ and the value of each affine factor for its weight gives a feasible lift of every point of this box and tent polytope. The lift is affine, so every feasible displacement in $y$ gives a feasible displacement in weights. Hence $y$ is stationary for $\Phi$ on this domain.

\emph{Tent equalities.} If some $y_{i\ell}<T(y_{i,\ell-1})$, increase it by a small $\zeta>0$. Proceed down its chain capping later values at their new upper limits. The change $r$ levels later has magnitude at most $2^r\zeta$. The directional derivative of $Q$ at the original point along this displacement is at most
\[
    -R_i4^{-\ell}\zeta\Big(1-\sum_{r=1}^{J_i-\ell}2^{-r}\Big)
        \le -2^{-2J}\zeta .
\]
By \Cref{eq:sigma} the error for $\Phi$ is at most $2^{J+1}\sigma\zeta$, strictly smaller. The segment to the new point is feasible since the lifted domain is polyhedral. This contradicts stationarity.
\end{proof}

\subsection{Decoding Every Rational Solution}\label{sec:decode-pf}
\begin{proof}[Proof of \Cref{thm:pf} for rational outputs]
Membership was proved in \Cref{sec:vertex}. For hardness, consider the instance constructed above.
Given a rational strictly positive PF allocation, we obtain rational stationary weights from \Cref{lem:stationary} and read off the root coordinates $x_i=y_{i0}$. By \Cref{lem:bind-pf} all the tent equalities hold.

\emph{Every coordinate lies on its grid.} Suppose there is at least one $x_i$ strictly between two consecutive knots of its mesh. Fix all coordinates at knots and let all other coordinates move in their respective open mesh intervals. Each free coordinate can move in either direction. On this cell every tent iterate is affine with integer intercept and slope $\pm 2^\ell$.

Remove constant factors and divide each remaining factor by its fixed positive scale $a$. This changes its logarithm by an additive constant. Its resulting linear part has the form $\pm 2^\ell e_i$ or $\pm(e_i-e_j)$, including the case of an edge with one fixed endpoint. The constant is $\beta/a$ plus an integer or a dyadic rational, so the leading residue at the designated negative valuation is unchanged. The three identical copies remain identical. The groups have the required rank property. At least one group remains by \Cref{eq:pairlogs}. Vanishing of all free partial derivatives would give exactly \Cref{eq:residues} at a rational vector, contradicting \Cref{lem:residue}. Thus every $x_i$ lies on its grid.

\emph{Every grid coordinate is Boolean.} Proceed in order $i=n,n-1,\ldots,1$. At step $i$ the later coordinates are Boolean and the earlier coordinates have denominators dividing $2^{J_{i-1}}$. Consequently
\[
      \partial_i f=\tfrac13-d_i+2\sum_j \omega_{ij}x_j,\qquad
      |\partial_i f|\ge 1/(3\cdot 2^{J_{i-1}}).
\]
The denominator is a power of two before adding $1/3$. On either adjacent cell the corresponding one-sided derivative of $\Phi$ restricted to the tent graph differs from $\partial_i f$ by at most
\[
       R_i2^{-J_i}+2^{J+1}\sigma <1/(6\cdot2^{J_{i-1}}).
\]
The first bound follows from \Cref{eq:restricted} and the second sums \Cref{eq:sigma} over the tent slopes. At an interior knot one can move in a feasible direction with strictly negative derivative. Hence $x_i$ is an endpoint. At zero $\partial_i f$ must be positive and at one it must be negative. This proves the induction.

At the resulting Boolean vector the same estimate holds for all inward derivatives. Flipping a vertex for a strictly larger cut would decrease the unperturbed integer objective by at least one. Even with the bias, this gives a negative inward derivative of magnitude at least $2/3$ for $f$, impossible. Thus the Boolean vector $x$ encodes a cut whose weight cannot be increased by moving one vertex. The construction has polynomially many inequalities of polynomial bit length, and the decoding uses only rational linear programming and arithmetic.
\end{proof}

\section{Proportional Fairness with Algebraic Outputs}\label{sec:algebraic}
This section completes the proof of \Cref{thm:pf} by reducing local Max-Cut to computing any strictly positive PF allocation in the algebraic representation of \Cref{sec:conventions}.

\paragraph{Overview.}
The reduction in \Cref{sec:pls} uses rationality only to show that every root coordinate lies on its grid. With algebraic outputs, a stationary point can have root coordinates strictly between grid points. We use several copies of the construction and ensure that, if this happens in all of them, some output probability has only defining polynomials of exponential degree. A decoder that reads this polynomial has enough time to solve local Max-Cut by exhaustive search.

For a graph with $n\ge1$ vertices, we use $n$ copies of the construction in \Cref{sec:cut,sec:lift}, which we call \emph{blocks}, and associate a different prime $q_b$ with each block $b$. We prove that $q_b$ divides the degree of a certain algebraic number $S$ whenever block $b$ has a root coordinate off its grid. If this happens in every block, the degree of $S$ is at least $\prod_bq_b>2^n$. Otherwise, some block encodes a locally optimal cut. Finally, we add an agent whose axis has a probability that determines $S$ through an invertible rational affine map. This last step is needed because a large degree of the field generated by \emph{all} probabilities would not imply that any single one of them has a long encoding.

\paragraph{Conventions.}
In this section, $N$ denotes the number of agents and $X$ an allocation. Entitlements are equal. By \Cref{lem:stationary}, for a strictly positive PF allocation with costs $z$, the weights $w_i=1/(Nz_i)$ are stationary for minimizing the sum of logarithms over the weight polyhedron. Every alternative with positive probability is tight, that is, has weighted cost one.

\subsection{The Blocks}\label{sec:alg-blocks}
We use the parameters $W,\Gamma,R_i,k,J_i,J$, the variables $y_{i\ell}$ with roots $x_i=y_{i0}$, and the function $Q$ from \Cref{sec:cut}. We call the groups of factors in \Cref{eq:pairlogs,eq:edgelogs,eq:linearlogs} \emph{ordinary}, and let $G$ be their number in one block. In block $b$, each ordinary group has $q_b$ factors with the same linear part, instead of $p+1$. For every root $x_i$, we include $H_b$ additional identical factors $1+\alpha x_i$, called \emph{anchors}. We choose the positive integers $q_b$ and $H_b$ in \Cref{sec:alg-primes} depending only on $n$, $G$ and $b$. Counting the additional agent, we set
\[
 N=1+\sum_{b=1}^n(q_bG+nH_b),\qquad
 t=2^{-100(J+k+1+\lceil\log_2(N+1)\rceil)},\qquad
 \epsilon=t^2,\qquad \alpha=t^8 .
\]
As before, $\lambda_0=\epsilon\Gamma$ and $\lambda_\ell=t^3\,128^{-\ell}$ for $\ell\ge1$, and each ordinary constant $\beta$ satisfies $|\beta-1|<\epsilon^5$. For each block, let $\Phi$ be the sum of the logarithms of all its factors, including the anchors, divided by $q_b\epsilon^2$.

We realize the factors as weights by the covering constraints in \Cref{sec:lift}, with one agent for each factor. For each anchor, we use \Cref{eq:coverlift} with $\beta=1$ and the single coefficient $l_{i0}=a=\alpha$. Let $\mathcal W_b$ be the resulting weight polyhedron of block $b$. Each of its alternatives charges at most three agents. For given weights, we say that a block is \emph{on the grid} if $x_i$ is a multiple of $2^{-J_i}$ for every $i$, and \emph{off the grid} otherwise.

\begin{lemma}[Blocks]\label{lem:alg-block}
At every stationary point of the sum of logarithms over $\mathcal W_b$, all weights lie in $[0.9,1.1]$ and equal the corresponding factors at a point $y$ with $y_{i\ell}=T^\ell(x_i)$ for all $i$ and $\ell$. This point is stationary for $\Phi$ on the polytope given by the box and the tent inequalities. If the block is on the grid, then all $x_i$ are Boolean and encode a cut whose weight cannot be increased by moving one vertex.
\end{lemma}
\begin{proof}
We check how the new multiplicities and the anchors affect the proofs of \Cref{lem:derivative,lem:bind-pf} and the decoding in \Cref{sec:decode-pf}.

\emph{Derivatives.} If all constants equal one, each ordinary group has the same normalized contribution as before, since we divide by $q_b$ instead of $p+1$. Perturbing the constants changes each partial derivative by at most $4G\epsilon^3$ in total. The anchors add at most $2H_b\alpha/(q_b\epsilon^2)$ to the derivative for a root. The error in \Cref{eq:sigma} is therefore at most
\[
 4t^2+40\epsilon^2\Gamma^4+4G\epsilon^3+2Nt^4<\sigma,
\]
by the choice of $t$, since $G\le N$ and $\Gamma^2\le2^k$.

\emph{Equalities.} The bounds on the weights and the equality of copies in the proof of \Cref{lem:bind-pf} use only the form of the covering constraints and the bounds on slopes and constants, which also hold for the anchors. For the pair equalities, we divide the directional derivative by $q_b\tau$. At a root, the sum of the coefficient magnitudes over the affected groups, with multiplicities relative to $q_b$, is at most
\[
 2\epsilon W+2\epsilon^2\Gamma^2+(H_b/q_b)\alpha
 \le \lambda_0/16 ,
\]
since $2W/\Gamma<1/512$ and $2\epsilon\Gamma+Nt^6/\Gamma<1/32$. The bounds $\lambda_\ell/16$ for the other variables and $\lambda_\ell/128$ for children do not change. Hence all pair equalities hold, and $y$ is stationary for $\Phi$. The tent equalities follow as before from $2^{J+1}\sigma<2^{-2J}$.

\emph{Blocks on the grid.} The induction in \Cref{sec:decode-pf} over $i=n,\ldots,1$ and the argument for improving flips use only that every $x_i$ lies on its grid and the bound in \Cref{eq:sigma}. They therefore apply to $\Phi$ without changes.
\end{proof}

\subsection{Choosing the Primes and the Constants}\label{sec:alg-primes}
Let $q_1,\ldots,q_n$ be the first $n$ primes greater than $16(n+1)(G+1)$. They have polynomial magnitude and can be found by trial division. Let $r_0$ be the integer with $2n<2^{r_0}\le4n$. For each block $b$, let $p_b$ be the least prime with
\[
 p_b\equiv1\pmod{q_b^2}\qquad\text{and}\qquad p_b\equiv 2b-1\pmod{2^{r_0}}.
\]
The two moduli are coprime, and both residues are coprime to their moduli. By Linnik's theorem~\citep{Xyl11}, $p_b$ is at most a fixed polynomial in $2^{r_0}q_b^2$, so we can also find it by trial division. The primes $p_1,\ldots,p_n$ are odd and distinct.

\paragraph{The number of anchors.}
Fix a block $b$ and write $p=p_b$ and $q=q_b$. We choose an integer $1\le H_b<p$ such that, for all $1\le m\le n$ and $0\le j\le G$, the element $K=H_bm+qj$ of $\mathbb F_p$ satisfies
\begin{equation}\label{eq:alg-avoid}
 K\ne0,\qquad K\ne-q\qquad\text{and}\qquad -K/(K+q)\notin(\mathbb F_p^\times)^q ,
\end{equation}
where $(\mathbb F_p^\times)^q$ is the set of $q$-th powers of nonzero elements. Such an integer exists. For fixed $m$ and $j$, the map from $H_b$ to $K$ is a bijection of $\mathbb F_p$, and $K\mapsto-K/(K+q)$ is injective for $K\ne-q$. There are $(p-1)/q$ nonzero $q$-th powers, so at most $2+(p-1)/q$ values of $H_b$ fail. Since $p>q^2$ and $q>16(n+1)(G+1)$, fewer than $p-1$ values fail for some of the $n(G+1)$ pairs $(m,j)$. We find a suitable $H_b$ by exhaustive search.

\paragraph{The constants.}
We write $\nu_p$ for the valuation of \Cref{sec:residue} at a prime $p$. We prescribe the valuation and the leading residue of $\beta/a$ for each ordinary factor with constant $\beta$ and scale $a>0$, at all primes $p_1,\ldots,p_n$ simultaneously.
\begin{itemize}
\item \emph{At the prime of its own block.} Number the ordinary groups of each block $g=1,\ldots,G$ in the same order, and set
\[
 s_g=-(G+2)(G+1-g).
\]
For the $q_b$ factors of group $g$ in block $b$, the valuation of $\beta/a$ at $p_b$ is $s_g$, and the residues of $p_b^{-s_g}\beta/a$ are the $q_b$ distinct $q_b$-th roots of unity in $\mathbb F_{p_b}$. These exist since $q_b$ divides $p_b-1$. We \emph{mark} the factor with residue $1$ in each group.
\item \emph{At the prime of another block.} The $q_bG$ ordinary factors of block $b$ have the distinct valuations $-1,\ldots,-q_bG$ at each $p_c$ with $c\ne b$, and leading residue $1$.
\end{itemize}
The anchors need no prescription, since $1/\alpha$ is a power of two and thus has valuation zero at every $p_b$.

These prescriptions can be met with $|\beta-1|<\epsilon^5$. For a given factor, let $s(p)<0$ and $r(p)\ne0$ be the prescribed valuation and residue at each prime $p$ among $p_1,\ldots,p_n$, and let $D=\prod_p p^{-s(p)}$ and $P=\prod_p p$. Let $B$ be the least integer with $B\equiv1\pmod P$ and $B>2P/\epsilon^5$. Set $\beta=au/(DB)$, where $u$ is an integer within $P$ of $DB/a$ with
\[
 u\equiv r(p)\,\frac{D}{p^{-s(p)}}\,B\pmod p\qquad\text{for each }p .
\]
Such an integer exists by the Chinese remainder theorem. The valuations and residues are as prescribed, and $|\beta-1|\le aP/(DB)<\epsilon^5$. All these numbers have polynomial bit length.

\subsection{Residues of a Block off the Grid}\label{sec:alg-local}
Consider stationary weights that are algebraic numbers, and a number field that contains all of them. Fix a block $b$ whose prime is $p=p_b$, and a prime $\mathfrak p$ of the number field above $p$. Let $v$ be the corresponding valuation, normalized such that $v(p)=1$. It extends $\nu_p$ and may take fractional values, and $v(0)=+\infty$. We denote the reduction of an element of nonnegative valuation to the residue field of $\mathfrak p$ by a bar. We use standard facts on extensions of number fields~\citep{Neu99}. Every prime of a number field lies below a prime of any finite extension, whose residue field contains the original one.

\paragraph{Stationarity within a cell.}
Consider any block, with multiplicity $q'$ of its ordinary groups and $H'$ anchors for each root. We fix each root coordinate that lies on its grid and call the other roots \emph{free}. Each free coordinate lies in the interior of a cell of its grid. Let $x$ be the vector of free coordinates. As in \Cref{sec:decode-pf}, on this cell each ordinary factor has the form
\begin{equation}\label{eq:alg-factor}
 \beta+a(c+A x),\qquad\text{where}\qquad
 A=0,\quad A=\pm2^\ell e_i^\top\quad\text{or}\quad A=\pm(e_i-e_j)^\top ,
\end{equation}
and $c$ is a dyadic rational, so $v(c)\ge0$. All factors of a group have the same $a$, $c$ and $A$. Since the free coordinates can move in both directions, \Cref{lem:alg-block} gives
\begin{equation}\label{eq:alg-stationary}
 \sum\frac{A}{\beta/a+c+A x}
   + H'\sum_{i\text{ free}}\frac{e_i^\top}{1/\alpha+x_i}=0 ,
\end{equation}
where the first sum is over all ordinary factors of the block. All denominators are positive real numbers.

\paragraph{Test directions.}
For a number $s$, we define a vector $d$ that approximates $x$ and by which we will multiply \Cref{eq:alg-stationary}. Add a coordinate with value zero to $x$, and call two coordinates equivalent if the valuation of their difference is greater than $s$. This is an equivalence relation. Choose one value of $x$ from each class, where we choose zero from the class of the additional coordinate, and let $d_i$ be the value chosen from the class of $x_i$. Since $A$ has one of the forms in \Cref{eq:alg-factor} and powers of two have valuation zero, we have
\begin{equation}\label{eq:alg-direction}
 v(A d-A x)>s,\qquad\text{and}\qquad v(A x)>s\ \Longrightarrow\ A d=0 .
\end{equation}
The same holds for $A=e_i^\top$, which is the form of the anchors. We call $d$ the \emph{test direction at level $s$}. If $v(Ax)\le s$, then \Cref{eq:alg-direction} implies $v(Ad)=v(Ax)$.

\begin{lemma}[No cancellation]\label{lem:alg-nocancel}
For every ordinary factor of every block, with prescribed valuation $s=\nu_p(\beta/a)<0$, we have
\[
 v(\beta/a+c+A x)=\min\{s,v(A x)\}.
\]
In particular, if $\beta_{cg}$ and $w_{cg}$ are the constant and the weight of the marked factor of group $g$ in block $c$, then $P_{cg}=\beta_{cg}/w_{cg}-1$ has nonnegative valuation.
\end{lemma}
\begin{proof}
Since $v(c)\ge0>s$, the equality can fail only if $v(Ax)=s$ and the leading residues of $\beta/a$ and $Ax$ cancel. In each block, this happens for at most one factor with a given valuation $s$. If $p$ is the prime of the block, the factors with valuation $s$ form a single group and have distinct residues. Otherwise, there is only one factor with valuation $s$.

Suppose that the equality fails for some factor of a block, and choose such a factor with the least $s$. Multiply \Cref{eq:alg-stationary} for this block by the test direction $d$ at level $s$. In the term of the chosen factor, the numerator has valuation $s$ and the denominator has a larger valuation, so the term has negative valuation. We show that all other terms have nonnegative valuation, which is a contradiction. Terms with $v(Ax)>s$ are zero. For any other ordinary factor with $v(Ax)\le s$, the numerator has valuation $v(Ax)$. The equality holds for this factor, since otherwise its prescribed valuation would be $v(Ax)\le s$, contradicting the choice of $s$ or the uniqueness for $s$. Hence its denominator has valuation at most $v(Ax)$. For an anchor of $x_i$ with $v(x_i)\le s<0$, both the numerator and the denominator have valuation $v(x_i)$, since $1/\alpha$ has valuation zero.

For the last claim, $\beta/w=(\beta/a)/(\beta/a+c+Ax)$ has valuation $s-\min\{s,v(Ax)\}\ge0$.
\end{proof}

\begin{lemma}[Residue degree]\label{lem:alg-residue}
Suppose that block $b$ is off the grid. Then there is a group $g$, which may depend on $\mathfrak p$, such that
\begin{enumerate}[nosep,label=(\roman*)]
\item $\overline{P_{bg}}$ has degree $q_b$ over $\mathbb F_{p}$, and
\item $v(P_{bj})\ge G+2$ for every $j<g$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $q=q_b$ and $H=H_b$, and let $h=\min_iv(x_i)$ over the free coordinates of block $b$, of which there is at least one.

\emph{The valuation $h$ is negative.} Suppose that $h\ge0$. In \Cref{eq:alg-stationary}, the denominator of each ordinary term has the negative valuation given by \Cref{lem:alg-nocancel}, so all ordinary terms have positive valuation. The term $H/(1/\alpha+x_i)$ has valuation at most zero, since $1\le H<p$. Their sum cannot be zero, which is a contradiction.

\emph{Reduction at level $h$.} Multiply \Cref{eq:alg-stationary} by the test direction $d$ at level $h$. No row has $v(Ax)<h$, and the terms of rows with $v(Ax)>h$ are zero. We reduce the remaining terms, for which $v(Ad)=v(Ax)=h$. Let $m\ge1$ be the number of free coordinates with $v(x_i)=h$. The anchors of each of them contribute $H$. An ordinary group $j$ contributes zero if $s_j<h$, by \Cref{lem:alg-nocancel}. It contributes $q$ if $s_j>h$, since the numerator and the denominator then have the same leading term. Let $j'$ be the number of groups that contribute $q$. If no remaining group had $s_g=h$, we would get $Hm+qj'=0$ in $\mathbb F_p$, contradicting \Cref{eq:alg-avoid}. Hence there is such a group $g$. It is unique, since the values $s_j$ are distinct.

\emph{The degree.} Let $u=\overline{p^{-h}Ax}\ne0$ for the row $A$ of group $g$, and let $K=Hm+qj'$. By \Cref{lem:alg-nocancel}, $u+r\ne0$ for each $q$-th root of unity $r\in\mathbb F_p$. The reduced equation is
\[
 0=K+\sum_{r^q=1}\frac{u}{u+r}
   =K+\frac{q u^q}{u^q+1}.
\]
For the second equality, we use that $\prod_{r^q=1}(U+r)=U^q+1$ for odd $q$ and take the logarithmic derivative. Thus $u^q=-K/(K+q)$, which by \Cref{eq:alg-avoid} is a nonzero element of $\mathbb F_p$ that is not a $q$-th power. The Frobenius automorphism maps $u$ to $\zeta u$ for some $q$-th root of unity $\zeta\in\mathbb F_p$. As $u\notin\mathbb F_p$, we have $\zeta\ne1$, so $\zeta$ has order $q$ and $u$ has degree $q$ over $\mathbb F_p$. The marked factor has residue $r=1$, so $\overline{P_{bg}}=1/(1+u)-1=-u/(1+u)$. This element generates the same field as $u$, which proves~(i).

\emph{Earlier groups.} For $j<g$, let $\beta$, $a$, $c$ and $A$ belong to the marked factor of group $j$. Then
\[
 P_{bj}=-\frac{c+Ax}{\beta/a+c+Ax} .
\]
The numerator has valuation at least $h$, and the denominator has valuation $s_j\le s_g-(G+2)=h-(G+2)$. This proves~(ii).
\end{proof}

\subsection{A Number of Large Degree}\label{sec:alg-read}
We combine the values $P_{bg}$ of the marked factors into a single number. Let
\[
 S=\sum_{b=1}^n\sum_{g=1}^G L_{bg}P_{bg},\qquad\text{where}\qquad
 L_{bg}=p_b^g\prod_{c\ne b}p_c^{G+1}.
\]
The coefficients $L_{bg}$ have polynomial bit length.

\begin{lemma}[Degree]\label{lem:alg-degree}
For algebraic stationary weights, $q_b$ divides $[\Q(S):\Q]$ for every block $b$ that is off the grid.
\end{lemma}
\begin{proof}
Take any prime $\mathfrak q$ of $\Q(S)$ above $p_b$ and a prime $\mathfrak p$ above $\mathfrak q$ in a number field that contains all weights. Let $g$ be the group in \Cref{lem:alg-residue} for $\mathfrak p$. We reduce $S/p_b^g$ modulo $\mathfrak p$. The terms $p_b^{j-g}P_{bj}$ with $j<g$ vanish, since $v(P_{bj})\ge G+2$. By \Cref{lem:alg-nocancel}, the other values $P_{cj}$ have nonnegative valuation. The terms of block $b$ with $j>g$ and those of all other blocks therefore vanish as well, since $L_{bj}/p_b^g$ and $L_{cj}/p_b^g$ for $c\ne b$ have the positive valuations $j-g$ and $G+1-g$, respectively. What remains is $\overline{P_{bg}}$ times a nonzero element of $\mathbb F_{p_b}$, which has degree $q_b$ over $\mathbb F_{p_b}$. Since $S/p_b^g$ is in $\Q(S)$, its residue lies in the residue field of $\mathfrak q$. Hence $q_b$ divides the residue degree $f_{\mathfrak q}$ of \emph{every} prime $\mathfrak q$ of $\Q(S)$ above $p_b$. The claim follows from the identity $\sum_{\mathfrak q}e_{\mathfrak q}f_{\mathfrak q}=[\Q(S):\Q]$, where $e_{\mathfrak q}$ denotes the ramification index~\citep{Neu99}.
\end{proof}

\paragraph{Reading the number from one probability.}
We now define the instance. Take the disjoint union of all blocks, whose weight polyhedron is $\prod_b\mathcal W_b$. We call its agents and alternatives \emph{old} and denote the cost vectors of the old alternatives by $c^a$. Let $i(b,g)$ be the agent of the marked factor of group $g$ in block $b$, and set
\[
 \rho=\frac1{100N},\qquad
 d_{i(b,g)}=\xi L_{bg}\beta_{bg},\qquad d_i=0\text{ for all other old agents }i,\qquad
 \theta_a=\rho(1+d\cdot c^a),
\]
where $1/\xi$ is one plus the maximum of $\sum_{b,g}L_{bg}\beta_{bg}c^a_{i(b,g)}$ over all old alternatives $a$. Then $d\cdot c^a\le1$ and $\theta_a\in[\rho,2\rho]$ for every $a$. We add an agent $0$, for a total of $N$ agents with equal entitlements. The instance has the following alternatives.
\begin{enumerate}[nosep]
\item For each old alternative $a$, an alternative with cost vector $(c^a,\theta_a)/(1+\theta_a)$, where the last coordinate is the cost of agent $0$.
\item For each old agent, an axis of cost $1/(1-\rho)$.
\item For agent $0$, an axis of cost one.
\end{enumerate}
This instance is axes-cutting, and each alternative charges at most four agents.

\begin{lemma}[Reading one probability]\label{lem:alg-axis}
At every strictly positive PF allocation $X$, agent $0$ has weight one, the weights of the old agents are stationary in their respective blocks, and $S=\kappa X_0+\kappa'$ for the probability $X_0$ of the axis of agent $0$ and rational numbers $\kappa\ne0$ and $\kappa'$ that depend only on the instance.
\end{lemma}
\begin{proof}
Let $w$ be the weights of the old agents, $w_0$ that of agent $0$, and $z$ the costs. The weight polyhedron consists of all $(w,w_0)$ with $w_0\ge1$, $w_i\ge1-\rho$ for every old agent $i$, and
\[
 w\cdot c^a+\theta_a(w_0-1)\ge1\qquad\text{for every old alternative }a.
\]
We use two properties of the blocks. First, the bounds on individual weights in \Cref{sec:lift} imply $w_i>1-\rho$ on $\prod_b\mathcal W_b$, since all scales are at most $t^2\Gamma$. Second, $(1+\rho)\one$ is in $\prod_b\mathcal W_b$, since the weights that realize $y=0$ are all less than $1+\rho$. Hence $\sum_ic_i^a\ge1/(1+\rho)$ for every old alternative $a$.

\emph{Agent $0$ has weight one.} Suppose that $w_0>1$. Then the axis of agent $0$ is not tight, so $X_0=0$ and $z_0\le2\rho$, which gives $w_0=1/(Nz_0)\ge1/(2N\rho)$. Since $w_i\ge1-\rho$ for every old agent $i$, every old alternative $a$ satisfies
\[
 w\cdot c^a+\theta_a(w_0-1)
 \ge \frac{1-\rho}{1+\rho}+\rho\Big(\frac1{2N\rho}-1\Big)>1 .
\]
Thus no alternative that charges agent $0$ is tight, which contradicts $z_0>0$.

\emph{Stationarity.} For $w_0=1$, the constraints for the old alternatives define $\prod_b\mathcal W_b$, on which the new axes of the old agents are not tight. Stationarity with $w_0$ fixed therefore implies stationarity in every block.

\emph{The affine map.} The allocation does not use the axes added for the old agents. For each old alternative $a$, let $Y_a$ be the probability of the corresponding alternative divided by $1+\theta_a$. Since $w_0=1$, we have $z_0=1/N$. The costs of agent $0$ and of the old agents, and the total probability, give
\[
 \frac1N=X_0+\sum_a\theta_aY_a,\qquad
 z_i=\sum_ac_i^aY_a\ \text{ for every old agent }i,\qquad
 \sum_aY_a=1-\frac1N .
\]
Moreover, $d_{i(b,g)}z_{i(b,g)}=\xi L_{bg}\beta_{bg}/(Nw_{bg})=\frac\xi NL_{bg}(P_{bg}+1)$. Substituting the definition of $\theta_a$ gives
\[
 \frac1N=X_0+\rho\left(1-\frac1N+
        \frac{\xi}{N}\Big(S+\sum_{b,g}L_{bg}\Big)\right).
\]
The coefficient of $S$ is nonzero, which proves the claim.
\end{proof}

\subsection{Decoding Every Algebraic Solution}\label{sec:alg-decode}
\begin{proof}[Proof of \Cref{thm:pf} for algebraic outputs]
Membership was shown in \Cref{sec:vertex}, since the local search returns rational probabilities. For hardness, consider the instance constructed above and any strictly positive PF allocation $X$ of it with algebraic probabilities. By \Cref{lem:alg-axis}, the corresponding weights are algebraic and stationary in each block.

\emph{Some block is on the grid, or the solution is long.} If every block is off the grid, \Cref{lem:alg-degree,lem:alg-axis} give
\[
 [\Q(X_0):\Q]=[\Q(S):\Q]\ \ge\ \prod_{b=1}^n q_b\ >\ 2^n ,
\]
since the primes $q_b$ are distinct. Every nonzero integer polynomial with root $X_0$ has at least this degree, and all its coefficients are listed. The encoding of the solution then has length greater than $2^n$.

\emph{Decoding.} For each block, we approximate each root $x_i$ to an error of less than $1/4$, round it to the nearest value in $\{0,1\}$, and test whether moving one vertex improves the resulting cut. If a block is on the grid, its roots are Boolean by \Cref{lem:alg-block}, so the rounding is exact and this block gives a solution. If no block gives a solution, then all blocks are off the grid. In this case, we compute a maximum cut by enumerating all $2^n$ cuts, which takes time polynomial in the length of the given solution.

\emph{Approximating the roots.} Consider the agent of a factor $\beta+\lambda_0x_i$ from \Cref{eq:pairlogs}. Her weight is $1/(Nz)$ for her cost $z$, so $x_i=(1/(Nz)-\beta)/\lambda_0$. We compute $\widehat z$ with $|\widehat z-z|\le\lambda_0/(100N)$ from approximations of the probabilities with polynomially many bits. By \Cref{lem:alg-block}, $z\ge1/(1.1N)$, and thus $\widehat z\ge1/(2N)$. The resulting error in $x_i$ is
\[
 \frac{|\widehat z-z|}{N\lambda_0\,\widehat z\, z}
 \le\frac{2.2N^2}{100N^2}<\frac14 .
\]
To approximate a probability given by a dense integer polynomial and an isolating interval, we compute the square-free part of the polynomial and bisect the interval, checking whether an endpoint or midpoint is a root. This takes polynomial time~\citep{GathenGerhard13}.

\emph{Size of the instance.} The numbers $J$ and $G$ are polynomial in the length of the graph, as in \Cref{sec:cut}. The primes $q_b$ and $p_b$ and the multiplicities have polynomial magnitude, so the numbers of agents and alternatives are polynomial. All costs have polynomial bit length.
\end{proof}

\section{Computing Allocations in the BE Core}\label{sec:upper}
This section proves membership in CLS for \Cref{thm:be}. By \Cref{lem:stationary}, PF requires supporting weights at which the weighted cost $w_iz_i$ of every agent $i$ equals $b_i$. For the BE core, it suffices that the weighted costs are close to these shares, where the allowed error depends on the denominator of the allocation. We give a test of this form that requires solving a single linear program (\Cref{sec:test}), and reduce computing an allocation that passes the test to computing an approximate KKT point (\Cref{sec:kkt,sec:rounding}).

\subsection{A Sufficient Condition}\label{sec:test}
Rescale the costs of each agent so that her least cost for an axis of hers is one. This preserves every guarantee in \Cref{sec:model}. Then $w_i\ge1$ throughout $\mathcal W$. Let $M\ge1$ be an integer upper bound on the entries of $C$, and let $D$ and $H$ be common denominators of its entries and of the shares $b_i$, respectively. Write $h_i=Hb_i$, which is an integer. Set
\[
 J=n!\big(D(M+1)\big)^n,\qquad K=DJH.
\]
Each vertex of $\mathcal W$ has a common coordinate denominator at most $J$. Indeed, after multiplying the tight column equations by $D$, this follows by Cramer's rule from an independent set of $n$ rows.

For a proposed rational allocation $x$, let $Q$ be the least positive integer such that $Qx$ is integral. We say that $x$ \emph{passes the test} if $z=Cx>0$ and
\begin{equation}\label{eq:test}
 \min_{w\in \mathcal F_x}\sum_i |w_i z_i-b_i|\ \le\ \frac{1}{2KQ}.
\end{equation}
In particular, $\mathcal F_x$ must be nonempty. The minimum can be computed by linear programming, using one auxiliary variable for each absolute value. Computing $Q$ as a least common multiple takes polynomial time.

\begin{lemma}[Bounded integer directions]\label{lem:integer}
If $x$ passes \Cref{eq:test}, then for every $d\in\Z^n$ with $\norm d\le H$ and $b\cdot d=0$, some $w^d\in \mathcal F_x$ satisfies $\sum_i d_iw_i^dz_i=0$. In particular $x$ is in the BE core.
\end{lemma}
\begin{proof}
Fix $d$ and set $L_d(w)=\sum_i d_iw_iz_i$. At any vertex of the bounded face $\mathcal F_x$, which is also a vertex of $\mathcal W$, this quantity is zero or has absolute value at least $1/(DJQ)$. Indeed the $z_i$ have common denominator dividing $DQ$. At weights $w$ attaining the minimum in \Cref{eq:test},
\[
 |L_d(w)|=\Big|\sum_i d_i(w_iz_i-b_i)\Big|
 \le \frac{H}{2KQ}=\frac{1}{2DJQ}.
\]
If the linear functional had no zero on the face, its values at all vertices would have the same strict sign, contradicting the last bound. Hence there is a zero, possibly at a different point for each $d$.

For a coalition $S$ take $d=H\one_S-h(S)\one$ with $h(S)=\sum_{i\in S}h_i$. This is an allowed integer direction, and $t=(1-\alpha)/(H b(S))$ gives the bounds in \Cref{eq:be} through $\one+td$. Apply \Cref{lem:line}.
\end{proof}

More generally, replacing $H$ in the direction bound and in $K$ by any larger integer protects all balanced directions up to that bound. The construction below depends polynomially on its binary encoding length. One keeps the original common denominator when forming the directions for coalitions.

\subsection{An Approximate KKT Point on an Exact Face}\label{sec:kkt}
We use the approximate KKT problem of \citet{FGHS23}. The input consists of a bounded rational polytope, well-behaved arithmetic circuits for a continuously differentiable function and its gradient, a common Lipschitz bound, and an accuracy $\delta>0$ encoded in binary. Computing an exactly feasible point that satisfies complementary slackness exactly and stationarity up to an error of at most $\delta$ in Euclidean norm belongs to CLS. The total formulation also permits witnesses against the stated regularity conditions. Our circuits below satisfy those conditions. We use only the implied coordinatewise bound on the residual. Exact complementarity ensures that all alternatives used by the resulting allocation are tight at the same weights.

Let $\Delta$ be the smallest positive entry of $C$ and choose a power of two $B>2/\Delta$ of polynomial bit length. Work on the nonempty polytope $\mathcal W_B=\mathcal W\cap[0,B]^n$. For example, $B\one$ is feasible. We need an objective with gradient close to $(b_i/w_i)_i$. We give the circuits explicitly, since the weights can range over an exponentially large interval.

\begin{lemma}\label{lem:circuit}
For dyadic $0<\delta<1$ we can construct well-behaved circuits for a $C^1$ function $f$ and its gradient with
\[
 \left|\partial_i f(w)-b_i/w_i\right|\le\delta\qquad(w\in \mathcal W_B).
\]
Their sizes and the encoding length of a common Lipschitz bound are polynomial in the input size and $\log(1/\delta)$.
\end{lemma}
\begin{proof}
Take the least integer $k\ge1$ with $2^{-k}\le\delta$. For $a=1,2,4,\ldots,B/2$, define on $[a,2a]$
\[
 t=1-\frac{s}{2a},\qquad
 r_a(s)=\frac1{2a}\left(\sum_{j=0}^{k-1}t^j+2t^k\right).
\]
Subtracting $1/s$ gives $t^k(2-1/(1-t))/(2a)$. This is between zero and $2^{-k}$ and vanishes at both endpoints. Thus these polynomials join continuously to a function $r$ on $[1,B]$. Extend $r$ constantly on the two tails. Set $L(s)=\int_1^s r(v)\,dv$ and $f(w)=\sum_i b_iL(w_i)$.

For each band evaluate the polynomial primitive from $a$ to $\clip_{[a,2a]}s=\min\{2a,\max\{a,s\}\}$. Summing these terms and adding $\min\{s-1,0\}+\max\{s-B,0\}/B$ gives $L(s)$. For the derivative sum $r_a(\clip_{[a,2a]}s)-r_a(a)$ over the bands and add one. The circuit for the derivative is valid at the joins as well. All constants have polynomial bit length. Balanced products for the powers have logarithmic depth in $k$, so each path uses only logarithmically many multiplications of two nonconstant quantities. The bound $|r_a'|\le(4+2k)/(4a^2)$ follows by differentiating on $0\le t\le1/2$. Since $0<r\le 2$, the number $10(k+n+1)$ is a common Lipschitz bound for $f$ and $\nabla f$.
\end{proof}

\begin{lemma}\label{lem:exactface}
Let $b_{\min}=\min_i b_i$ and $\delta<\min\{b_{\min}/(4B),1/(8nB)\}$. From a $\delta$-KKT solution for this circuit we can compute in polynomial time a rational allocation $x^0$ and weights $w\in \mathcal F_{x^0}\cap \mathcal W_B$ with
\begin{equation}\label{eq:raw}
 \sum_i |w_i(Cx^0)_i-b_i|\le 8nB\delta .
\end{equation}
\end{lemma}
\begin{proof}
Let $w$ be the KKT point. The lower box bounds are slack. If $w_i=B$, every column incident to $i$ is slack since $B\Delta>2$. At this coordinate the stationarity residual is the positive derivative plus a nonnegative multiplier for the upper bound. It exceeds $\delta$ by \Cref{lem:circuit}, a contradiction. Thus all box bounds are slack.

Find nonnegative multipliers $\lambda_a$ supported on the tight columns with $\norm{\nabla f(w)-C\lambda}\le\delta$. This is a feasible rational LP by the KKT guarantee, even if the multipliers were not returned. Then $|(C\lambda)_i-b_i/w_i|\le 2\delta$. Put $R=\sum_a\lambda_a$. Tightness gives $R=w\cdot C\lambda$, so $|R-1|\le2nB\delta$ and $R>1/2$. Normalize $x^0=\lambda/R$. We have $w\in \mathcal F_{x^0}$ and
\[
 \sum_i|w_i(Cx^0)_i-b_i|
 \le \frac{2nB\delta+|1-R|}{R}\le8nB\delta .
\]
\end{proof}

\subsection{Choosing the Denominator}\label{sec:rounding}
The denominator of $x^0$ may grow with the requested accuracy. Rounding each coordinate independently to the nearest multiple of $1/q$ would introduce an error of order $1/q$ with too large a coefficient. As \citet{PublicCore26} do for public goods, we therefore use simultaneous Diophantine approximation~\citep{LLL82,Schrijver86}. Given $u\in\Q^m$ and $0<\gamma<1$, one can compute in polynomial time an integer $q$ and $p\in\Z^m$ such that
\[
 1\le q\le 2^{m(m+1)}\gamma^{-m},\qquad \norm{qu-p}\le\gamma .
\]

\begin{proposition}\label{prop:refinement}
Computing a rational allocation that passes the test in \Cref{eq:test} belongs to CLS.
\end{proposition}
\begin{proof}
Before calling the KKT problem, set
\[
 \gamma=\frac1{16KnBmM},\qquad Q_{\max}=\left\lceil 2^{m(m+1)}\gamma^{-m}\right\rceil
\]
and take the largest inverse power of two $\delta$ with
\[
 \delta<\min\left\{\frac{b_{\min}}{4B},\frac1{8nB},
                         \frac1{64KnB Q_{\max}}\right\}.
\]
All these numbers have polynomial bit length. Apply \Cref{lem:circuit,lem:exactface} and then simultaneous approximation to $u=x^0$. Since $\gamma<1$ and $m\gamma<1$, integrality implies $p\ge0$, $\supp p\subseteq\supp x^0$ and $\one^\top p=q$. Thus $x=p/q$ is an allocation and $w\in \mathcal F_x$. For these weights,
\[
 \sum_i |w_i(Cx)_i-b_i|\le 8nB\delta+nBmM\,\frac{\gamma}{q}
 <\frac1{2Kq}\le\frac1{2KQ},
\]
where $Q$ is the least common denominator of $x$. Since $1/(2Kq)< b_{\min}$, all costs are positive. The output passes the test and has denominator at most $Q_{\max}$.
\end{proof}

By \Cref{lem:integer}, this proves the membership part of \Cref{thm:be}. Since the BE core is contained in the zero-externality core, computing an allocation in the zero-externality core also belongs to CLS.

\section{Hardness for the BE Core and the Zero-Externality Core}\label{sec:lower}
In this section, we prove the hardness part of \Cref{thm:be}. All entitlements are equal. The reduction uses only one consequence of an allocation with cost vector $z$ being in the BE core, which also holds if the allocation is in the zero-externality core. For every coalition $S$ with $|S|=n/2$, there is no $y\in\mathcal C$ satisfying
\begin{equation}\label{eq:zero}
 y_i\le 2z_i\quad(i\in S),\qquad y_i=0\quad(i\notin S),
 \qquad\text{with strict inequality for some }i\in S .
\end{equation}
We call an allocation \emph{valid} if it has this property.

We reduce from the problem of computing a KKT point of a quadratic function on a box~\citep{FGHS24}. Given a rational quadratic $f$ on $[0,1]^d$ and a binary accuracy $0<\tau\le1/4$, the task is to find $x$ in this box with
\begin{equation}\label{eq:box}
 x_i>0\ \Longrightarrow\ \partial_i f(x)\le\tau,\qquad
 x_i<1\ \Longrightarrow\ \partial_i f(x)\ge-\tau .
\end{equation}
\citet{FGHS24} prove that this problem is CLS-hard. The bound on $\tau$ is without loss of generality, since decreasing $\tau$ only strengthens the requirement. In this section, $x$ denotes a point of the box, not an allocation.

The plan is as follows. An allocation determines a linear objective on the weight polyhedron. By changing the coalition, we can perturb this objective in certain directions, and \Cref{eq:zero} controls the change in its minimum (\Cref{sec:counts}). We build a polyhedron whose unperturbed minimization problem encodes a strongly convex approximation to $f$ plus a linear term depending on the allocation (\Cref{sec:sparse,sec:poly}). The perturbations force that term to cancel the gradient of the added curvature, to within the required accuracy (\Cref{sec:cancel}).

\subsection{From Coalitions to Linear Objectives}\label{sec:counts}
We first describe a conversion that applies to every instance in which each agent has an axis with cost one and each alternative charges at most two agents. We call the agents of this instance \emph{types}, and let $M$ be their number. In this section, $\mathcal W$ denotes the weight polyhedron of this instance, $\{w\ge0:w\cdot c^a\ge1\ \forall a\}$. The conversion has two steps.
\begin{itemize}
\item \emph{Reserve types.} Add $M$ types, each of which is charged only by an axis with cost one. There are now $2M$ types, and the weight polyhedron is $\mathcal W'=\mathcal W\times[1,\infty)^M$.
\item \emph{Copies.} Replace each type by 256 agents, so that $n=512M$. Replace each alternative by all variants obtained by choosing, for each type that it charges, a single agent of that type who bears the cost.
\end{itemize}
There are at most $256^2$ variants per alternative, each of which charges at most two agents, and every agent has an axis with cost one.

An allocation of the resulting instance gives an allocation for the $2M$ types, in which the cost of each type is the sum of its agents' costs. Conversely, given an allocation for the types, we can divide the cost of each type among its agents in arbitrary proportions. For each alternative, we choose the charged agent of each affected type independently according to these proportions.

\begin{lemma}\label{lem:counts}
Consider a valid allocation of the resulting instance. For each of the $M$ original types $j$, let $r_j$ be $2M$ times the total cost of the agents of type $j$. Then
\begin{equation}\label{eq:masks}
 \min_{w\in \mathcal W}r\cdot w=M\qquad\text{and}\qquad
 \min_{w\in \mathcal W}\sum_{j=1}^M q_j r_jw_j\le\sum_{j=1}^M q_j
 \quad\text{for every }q\in\{\tfrac{64}{128},\tfrac{65}{128},\ldots,\tfrac{192}{128}\}^M .
\end{equation}
\end{lemma}
\begin{proof}
Define $r'_j$ in the same way for all $2M$ types $j$. We first show that
\begin{equation}\label{eq:allmasks}
 \min_{w\in\mathcal W'}\sum_{j=1}^{2M}q'_jr'_jw_j\le 2M
 \quad\text{for every }q'\in\{\tfrac{64}{128},\ldots,\tfrac{192}{128}\}^{2M}\text{ with }\sum_{j=1}^{2M}q'_j=2M .
\end{equation}
Let $S$ consist of the $128q'_j$ agents with the highest costs in each type $j$. Then $|S|=256M=n/2$. By \Cref{eq:zero}, the members of $S$ of type $j$ may have a total cost of at least
\[
 2\cdot\frac{128q'_j}{256}\cdot\frac{r'_j}{2M}=\frac{q'_jr'_j}{2M}.
\]
By linear programming duality, the minimum in \Cref{eq:allmasks} is the maximum total amount of alternatives for the $2M$ types such that the cost of each type $j$ is at most $q'_jr'_j$. If this amount were larger than $2M$, dividing by it would give an allocation for the types in which each type $j$ with $r'_j>0$ has a cost strictly below $q'_jr'_j/(2M)$, and each other type has cost zero. We could divide the cost of each type among its members in $S$ in proportion to their bounds in \Cref{eq:zero}. All members of $S$ with a positive bound would then be strictly below it. Some member has a positive bound, since every alternative charges some type. This would contradict that the allocation is valid.

Let $A=\min_{w\in\mathcal W}r\cdot w$, and let $R$ be the sum of $r'_j$ over the reserve types. The minimum in \Cref{eq:allmasks} separates into a minimum over $\mathcal W$ and the sum of $q'_jr'_j$ over the reserve types. For $q'=\one$, it equals $A+R$. It is at least $2M$, since every $w\in\mathcal W'$ gives every alternative a weighted cost of at least one. Hence $A+R=2M$. Taking $q'_j=3/2$ for the original types and $q'_j=1/2$ for the reserve types gives $\frac32A+\frac12R\le2M$, and the opposite choice gives $\frac12A+\frac32R\le2M$. Therefore $A=R=M$.

Next, change $q'=\one$ by $1/2$ for one reserve type and by $-1/2$ for another. \Cref{eq:allmasks} implies that $r'_j$ for the first is at most that for the second. By symmetry, $r'_j$ is the same for all reserve types, so $r'_j=1$ for each of them. For any $q$ as in \Cref{eq:masks}, let $q'$ be $q$ on the original types and $2-q_j$ on the $j$th reserve type. Subtracting the contribution $\sum_j(2-q_j)$ of the reserve types from \Cref{eq:allmasks} gives \Cref{eq:masks}.
\end{proof}

\subsection{A Convex Quadratic with Two Variables per Constraint}\label{sec:sparse}
Let $\nu=1/(1+2\norm{\nabla^2f})$, using the maximum absolute row sum for the matrix norm, and set
\[
 \beta=\frac{\nu\tau}{10^6},\qquad \eta=\frac{\beta^2}{10^6},\qquad
 g(x)=\nu f(x)+\kappa\sum_{i=1}^d(x_i-1/2)^2 .
\]
We choose $\kappa\in[1,2)$ in \Cref{sec:poly}. For every such $\kappa$, the matrix $\nabla^2g$ is strictly diagonally dominant and has eigenvalues at least $3/2$. We represent $g$ by a linear program with two variables per constraint, starting with the square function. The following network is due to \citet{DS18}, and \citet{KMN26} use it to represent the square function by a linear program. We include the short proof. Write $(t)_+=\max\{t,0\}$.

\begin{lemma}[Square function]\label{lem:square}
For every power of two $K$, we can construct in time polynomial in $\log K$ a directed network with a source, a sink, $O(\log K)$ arcs, and a rational capacity $\gamma_e>0$ and length $\ell_e\ge0$ for each arc $e$, in which every vertex except the sink has an outgoing arc, such that the following holds. Fix potentials in $[0,1]$ for the source and the sink, and let $t$ be the potential of the sink minus that of the source. Then the minimum of
\begin{equation}\label{eq:network}
 \sum_{e=(p,q)}\gamma_e\big(\pi_q-\pi_p-\ell_e\big)_+
\end{equation}
over potentials $\pi_p$ for the remaining vertices is
\[
 H_K(t)=\frac1K\sum_{k=0}^{K-1}\Big(t-\frac kK\Big)_+ ,
\]
and it is attained by potentials in $[0,1]$. Moreover, $|H_K(t)+H_K(-t)-t^2/2|\le1/K$ for all $t\in[-1,1]$.
\end{lemma}
\begin{proof}
\emph{Construction.} We construct networks with maximum flow $1,2,4,\ldots,K$ such that the minimum length of a flow of value $F$, weighted by the amount of flow on each arc, is a piecewise linear function of $F$ with slope $k$ on $[k,k+1]$ for each integer $k$. The first network is a single arc with capacity one and length zero. Suppose that we have such a network with maximum flow $V$, source $p$, sink $q$ and minimum length function $P$. We add a new source $p'$ and a new sink $q'$, arcs $(p',p)$ and $(q,q')$ of length zero, and arcs $(p',q)$ and $(p,q')$ of length $V-1/2$. All four arcs have capacity $V$.

Consider a flow of value $F\le2V$ in the new network that sends $\xi$ units through the old one, and $\phi$ and $\phi'$ units along $(p',q)$ and $(p,q')$. Then $F=\xi+\phi+\phi'$, and the arcs $(p',p)$ and $(q,q')$ carry $\xi+\phi'$ and $\xi+\phi$ units. The capacities of the latter give $\xi+F\le2V$, so $\xi\le\min\{F,2V-F\}$. The minimum length for a given $\xi$ is $P(\xi)+(V-1/2)(F-\xi)$. It is decreasing in $\xi$, since the slopes of $P$ are at most $V-1$. Hence it is optimal to choose $\xi=\min\{F,2V-F\}$, which is feasible with $\phi=\phi'=(F-\xi)/2$. For $F\le V$, the minimum length is $P(F)$. For $F=V+k+\zeta$ with an integer $0\le k<V$ and $\zeta\in[0,1]$, the slope is $2(V-1/2)-(V-k-1)=V+k$. This proves the claim for the new network.

\emph{Duality.} Take the network with maximum flow $K$ and divide all capacities and lengths by $K$. The minimum length function then has slope $k/K$ on $[k/K,(k+1)/K]$. Hence $H_K(t)$ is the maximum of $tF$ minus the length over all flows of any value $F$. For any potentials of the remaining vertices, $tF$ is the sum over all arcs $e=(p,q)$ of the flow on $e$ times $\pi_q-\pi_p$. If we drop flow conservation at the remaining vertices, the maximum for given potentials is therefore \Cref{eq:network}, attained by using each arc fully or not at all. By linear programming duality, the minimum over the potentials is $H_K(t)$. Clipping all potentials to $[0,1]$ does not change those of the source and the sink and does not increase any term in \Cref{eq:network}, since $\ell_e\ge0$.

\emph{Approximation.} For $t\in[0,1]$, we have $H_K(-t)=0$, and $H_K(t)$ is a left Riemann sum of the nonincreasing function $v\mapsto(t-v)_+\le1$ on $[0,1]$, whose integral is $t^2/2$. The error is thus at most $1/K$. The case $t<0$ is symmetric.
\end{proof}

\begin{lemma}[Representation of $g$]\label{lem:sparse}
In polynomial time, we can construct variables $u_j\ge0$ for $j$ in a finite set $J$, rational coefficients $\theta_j>0$, and constraints with the following properties.
\begin{enumerate}[label=(\roman*),nosep]
\item Each constraint has the form $u+u'\ge a$ with $0<a\le1$, where $u$ and $u'$ are two different variables among $(u_j)_{j\in J}$ and $u_i^+,u_i^-$ for $i\in[d]$, and at least one of them is in $(u_j)_{j\in J}$.
\item For $x\in[0,1]^d$, let $\phi(x)$ be the minimum of $\sum_{j\in J}\theta_ju_j$ subject to the constraints when $u_i^+=x_i$ and $u_i^-=1-x_i$ for all $i$. Then $|\phi(x)-g(x)-C_0|\le\eta$ for a constant $C_0$ and all $x\in[0,1]^d$.
\end{enumerate}
An integer $\Theta\ge\max\{1,\sum_{j\in J}\theta_j\}$ of polynomial bit length can be computed without knowing $\kappa$.
\end{lemma}
\begin{proof}
\emph{Decomposition into squares.} Let $(h_{ij})$ be the entries of $\nabla^2g$. We write $g$ as an affine function plus nonnegative multiples of terms $t^2/2$. For each $i<j$ with $h_{ij}\ne0$, we use the coefficient $|h_{ij}|$ and $t=x_i-x_j$ if $h_{ij}<0$, or $t=x_i-(1-x_j)$ if $h_{ij}>0$. For each $i$, we use the coefficient $h_{ii}-\sum_{j\ne i}|h_{ij}|>0$ and $t=x_i$. The Hessian of the sum of these terms is $\nabla^2g$. The coefficients sum to at most $\sum_ih_{ii}\le5d$. We choose a power of two $K\ge5d/\eta$ and replace each $t^2/2$ by $H_K(t)+H_K(-t)$. By \Cref{lem:square}, the total error is at most $5d/K\le\eta$.

\emph{Linear programs.} Each $H_K(t)$ or $H_K(-t)$ is the minimum in \Cref{eq:network} for a separate copy of the network, in which the potentials of the source and the sink are two of $x_i$, $1-x_i$ and zero. We replace each term $(\pi_q-\pi_p-\ell_e)_+$ by $y_e-\pi_p$ for a new variable $y_e$ with $y_e\ge\pi_p$ and $y_e\ge\pi_q-\ell_e$. To obtain nonnegative coefficients, we express potentials through their complements $\bar\pi_p=1-\pi_p$. For $e=(p,q)$, we have the constraints and the objective term
\[
 y_e+\bar\pi_p\ge1,\qquad y_e+\bar\pi_q\ge1-\ell_e,\qquad \gamma_e(y_e+\bar\pi_p-1).
\]
The variables $y_e$ and the complements $\bar\pi_p$ of the potentials that are not fixed are in $(u_j)_{j\in J}$. If $\pi_p=x_i$, then $\bar\pi_p=u_i^-$, and if $\pi_p=1-x_i$, then $\bar\pi_p=u_i^+$. If $\pi_p=0$, then $\bar\pi_p=1$ and its constraints are redundant. We drop constraints with a nonpositive right side and constants in the objective. We may require $\bar\pi_p\ge0$ by \Cref{lem:square}. The coefficient of each $\bar\pi_p$ is positive, since every vertex other than the sink has an outgoing arc.

\emph{Terms in $x$.} The objective also contains multiples of $x_i$ and $1-x_i$ from the networks and from the affine part of $g$. After adding a constant, all their coefficients are nonnegative, since $-x_i=(1-x_i)-1$. For each positive term $\theta u_i^\pm$, we introduce a new variable $u_j$ with coefficient $\theta_j=\theta$ and the constraint $u_j+u_i^\mp\ge1$. Its minimum value is $1-u_i^\mp=u_i^\pm$.

\emph{The bound $\Theta$.} Let $\Gamma$ be the sum of the capacities in one network. Each of the two networks for a square contributes at most $2\Gamma$ to the sum of the coefficients, before multiplying by the coefficient of the square. The coefficients of the affine part of $g$ are affine in $\kappa$, so the sum of their absolute values is at most its maximum $\Gamma'$ over $\kappa\in\{1,2\}$. Hence we can choose $\Theta=\lceil1+\Gamma'+20d\Gamma\rceil$.
\end{proof}

Every right side in the constraints is at most one. Hence replacing any variable larger than one by one preserves all constraints. In particular, there is a minimizer in \Cref{lem:sparse} with $u_j\le1$ for all $j\in J$.

\subsection{The Weight Polyhedron}\label{sec:poly}
Let $\Theta$ be as in \Cref{lem:sparse}, and set
\begin{equation}\label{eq:scales}
 \epsilon=\frac{\beta}{1000\,\Theta},\qquad
 s_l=\epsilon\,64^{-l},\qquad
 L=\min\{l\ge0:s_l\le\beta\epsilon^2\},\qquad
 \kappa=\sum_{l=0}^L64^{-2l}.
\end{equation}
Then $1\le\kappa<2$, $\epsilon\Theta\le1/1000$ and $\epsilon^2\Theta^2=\eta$. We now construct $g$ and the variables of \Cref{lem:sparse} for this $\kappa$.

Each type corresponds to a variable $u\ge0$ and has a \emph{width} $\delta>0$, and we express its weight as $1+\delta u$. There are the following $M=2d(L+1)+|J|$ types.
\begin{itemize}
\item For each $i\in[d]$ and $0\le l\le L$, there are two types with variables $u_{il}^+,u_{il}^-$ and width $s_l$. We identify $u_{i0}^+,u_{i0}^-$ with the variables $u_i^+,u_i^-$ of \Cref{lem:sparse}.
\item For each $j\in J$, there is one type with variable $u_j$ and width $\epsilon^2\theta_j$.
\end{itemize}
We impose the constraints of \Cref{lem:sparse} and, for every $i\in[d]$,
\begin{equation}\label{eq:links}
 u_{il}^++u_{il}^-\ge1\quad(0\le l\le L),\qquad
 u_{il}^++u_{i0}^-\ge1,\quad u_{il}^-+u_{i0}^+\ge1\quad(1\le l\le L).
\end{equation}
Each constraint has the form $u+u'\ge a$ for two types. If $w,w'$ are their weights and $\delta,\delta'$ their widths, it is equivalent to
\[
 \frac{w/\delta+w'/\delta'}{1/\delta+1/\delta'+a}\ge1 .
\]
Hence it is the constraint of $\mathcal W$ for an alternative that charges only these two types. The constraints $u\ge0$ correspond to axes with cost one. This defines the instance to which we apply the conversion of \Cref{sec:counts}. As before, clipping variables to at most one preserves all constraints.

\begin{lemma}\label{lem:pairs}
Let $r$ be obtained from a valid allocation as in \Cref{lem:counts}.
\begin{enumerate}[label=(\roman*),nosep]
\item Each type $j$ of width $\delta$ satisfies $1/(1+\delta)\le r_j\le1$.
\item For every $q\in[1/2,3/2]^M$, every minimizer of $\sum_j q_jr_jw_j$ over $\mathcal W$ satisfies, for some $x\in[0,1]^d$,
\begin{equation}\label{eq:bind-original}
 u_{il}^+=x_i\quad\text{and}\quad u_{il}^-=1-x_i\qquad(i\in[d],\ 0\le l\le L).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Part (i).} We apply \Cref{eq:masks} to $q=\one\pm\frac12e_j$. For $q=\one+\frac12e_j$, the minimum is at least $M+r_j/2$, since $r\cdot w\ge M$ and $w_j\ge1$, and at most $M+1/2$. Hence $r_j\le1$. For $q=\one-\frac12e_j$, choose a minimizer with all variables at most one. Then $M-r_jw_j/2\le M-1/2$, so $r_j\ge1/w_j\ge1/(1+\delta)$.

\emph{Part (ii).} By part~(i), the objective has a positive coefficient for every variable $u$. Hence all variables of a minimizer are at most one. Suppose that $u_{i0}^++u_{i0}^->1$ for some $i$. We decrease a positive one of these two variables by a sufficiently small $\zeta>0$, and increase by $\zeta$, but to at most one, every variable $u_j$ with $j\in J$ and every variable $u_{il}^\pm$ with $l\ge1$ that shares a constraint with it. All constraints remain satisfied, since their right sides are at most one. By part~(i), the decrease saves at least $\frac12\cdot\frac{\epsilon}{1+\epsilon}\,\zeta\ge\epsilon\zeta/4$, whereas the increases cost at most
\[
 \frac{3\zeta}2\bigg(\sum_{l=1}^Ls_l+\sum_{j\in J}\epsilon^2\theta_j\bigg)
 \le\frac{3\zeta}{2}\Big(\frac{\epsilon}{63}+\epsilon^2\Theta\Big)<\frac{\epsilon\zeta}4 .
\]
This contradicts optimality. Hence $u_{i0}^+=x_i$ and $u_{i0}^-=1-x_i$ for some $x_i\in[0,1]$. For $l\ge1$, \Cref{eq:links} gives $u_{il}^+\ge x_i$ and $u_{il}^-\ge1-x_i$. These lower bounds already imply $u_{il}^++u_{il}^-\ge1$, and there are no other constraints on these variables. Since their coefficients are positive, both bounds are tight.
\end{proof}

\subsection{Cancellation across Consecutive Scales}\label{sec:cancel}
Let $r$ be obtained from a valid allocation as in \Cref{lem:counts}. Define
\[
 \mu_i=\frac{1}{\epsilon^2}\sum_{l=0}^L s_l(r_{il}^+-r_{il}^-),
 \qquad G(x)=g(x)+\mu\cdot x ,
\]
and let $\hat x$ be the unique minimizer of $G$ on the box. We first show that every $w\in\mathcal W$ satisfying \Cref{eq:bind-original} for some $x\in[0,1]^d$ also satisfies
\begin{equation}\label{eq:curvature}
 r\cdot w-M\ \ge\
 \epsilon^2\left(\frac12\|x-\hat x\|_2^2-4\eta\right).
\end{equation}

For given $x$, consider the minimum of $r\cdot w$ over all such $w$. Subtracting a constant that does not depend on $x$ and dividing by $\epsilon^2$ gives $\mu\cdot x$ plus the minimum of $\sum_{j\in J}r_j\theta_ju_j$ subject to the constraints of \Cref{lem:sparse}. By \Cref{lem:pairs}, $0\le1-r_j\le\epsilon^2\theta_j$. Since both minima are attained with $u_j\le1$ for all $j\in J$, the latter minimum differs from $\phi(x)$ by at most $\sum_{j\in J}\epsilon^2\theta_j^2\le\epsilon^2\Theta^2=\eta$. By \Cref{lem:sparse}, the result is within $2\eta$ of $G(x)+C_0$. By \Cref{lem:counts,lem:pairs}, the minimum over all $x$ corresponds to $r\cdot w=M$. Comparing the values at $x$ and at $\hat x$ gives $r\cdot w-M\ge\epsilon^2(G(x)-G(\hat x)-4\eta)$. Since the eigenvalues of $\nabla^2G$ are at least $3/2$, the first-order condition at $\hat x$ gives $G(x)-G(\hat x)\ge\frac12\|x-\hat x\|_2^2$. This proves \Cref{eq:curvature}.

\begin{lemma}[Paired perturbations]\label{lem:perturbation}
Suppose that $q=\one+d'$ and $q=\one-d'$ both satisfy the condition in \Cref{eq:masks}, and that $d'$ is zero on the types in $J$. Write
\[
 V(x)=\sum_{j:d'_j\ne0}d'_j\big(r_jw_j(x)-1\big),
\]
where $w_j(x)$ is the weight of type $j$ given by \Cref{eq:bind-original}. Then
\begin{equation}\label{eq:cancel}
 |V(\hat x)|\le4\eta\epsilon^2+\frac{\|\nabla V\|_2^2}{2\epsilon^2}.
\end{equation}
\end{lemma}
\begin{proof}
For each sign, choose a minimizer of the objective in \Cref{eq:masks} for $q=\one\pm d'$. It satisfies \Cref{eq:bind-original} for some $x$ by \Cref{lem:pairs}, and $r\cdot w-M\pm V(x)\le0$ by \Cref{eq:masks}. The two minimizers may differ. By \Cref{eq:curvature} and since $V$ is affine, we have for each sign
\[
 \pm V(\hat x)\le4\eta\epsilon^2+\|\nabla V\|_2\|x-\hat x\|_2
                     -\frac{\epsilon^2}{2}\|x-\hat x\|_2^2
 \le4\eta\epsilon^2+\frac{\|\nabla V\|_2^2}{2\epsilon^2}.\qedhere
\]
\end{proof}

Using a single type at level zero in this lemma would leave a slope of order $\epsilon$. Its squared contribution in \Cref{eq:cancel} could be of constant order. Instead, we combine two types describing the same variable at consecutive scales. The slope then drops from order $s_l$ to order $s_l^2$.

\begin{lemma}\label{lem:recover}
For each $i\in[d]$, $|\mu_i-\kappa(1-2\hat x_i)|\le20\beta$.
\end{lemma}
\begin{proof}
Fix $i$ and one sign, and let $X=\hat x_i$ for the sign $+$ and $X=1-\hat x_i$ for the sign $-$. We suppress $i$ and the sign and write $D_l=r_l(1+s_lX)-1$. For $l<L$, take $d'$ equal to $1/128$ at level $l$, $-64/128$ at level $l+1$ and zero elsewhere. Since $s_l=64s_{l+1}$, the gradient norm of $V$ is
\[
 \frac{s_l}{128}|r_l-r_{l+1}|\le\frac{s_l^2}{128},
\]
where we used \Cref{lem:pairs}. At the last level, use $1/128$ alone, with gradient norm at most $s_L/128$. Applying \Cref{lem:perturbation} and multiplying by 128 gives
\begin{align*}
 |D_l-64D_{l+1}|&\le512\eta\epsilon^2+s_l^4/\epsilon^2 &&(l<L),\\
 |D_L|&\le512\eta\epsilon^2+s_L^2/\epsilon^2 .
\end{align*}
Expand $D_l$ as the weighted sum of these successive differences and the terminal term. The coefficients are $64^{k-l}=s_l/s_k$ for level $k\ge l$. Thus
\begin{equation}\label{eq:small-D}
 |D_l|\le
 521\eta\epsilon^2\,s_l/s_L+2s_l^4/\epsilon^2+s_ls_L/\epsilon^2
 \le 4\beta s_l .
\end{equation}
For the first bound, use $512\sum_{k\ge0}64^{-k}<521$ and $\sum_{k\ge0}64^{-3k}<2$. For the second, use $\beta\epsilon^2/64<s_L\le\beta\epsilon^2$, $\eta=\beta^2/10^6$ and $s_l\le\epsilon\le\beta/1000$.

Dividing by $1+s_lX$, we obtain from \Cref{eq:small-D} that
\[
 \big|r_l-(1-s_lX)\big|\le 4\beta s_l+s_l^2\le5\beta s_l .
\]
Taking the difference of the two signs and using $\sum_l s_l^2=\kappa\epsilon^2$ gives
\[
 |\mu_i-\kappa(1-2\hat x_i)|\le 10\kappa\beta\le20\beta .\qedhere
\]
\end{proof}

\begin{proof}[Proof of \Cref{thm:be}]
Membership was proved in \Cref{sec:upper}. For hardness, consider a valid allocation for the instance constructed above.
By \Cref{lem:recover}, the gradient of $G$ at $\hat x$ differs from $\nu\nabla f(\hat x)$ in maximum norm by at most $20\beta$. Indeed, the derivative of $\kappa(x_i-1/2)^2$ cancels the main term of $\mu_i$. Thus the first-order conditions for the minimizer $\hat x$ of $G$ imply \Cref{eq:box} up to error $20\beta/\nu$ for $f$.

We need not compute $\hat x$ exactly. Minimize $r\cdot w$ over $\mathcal W$ by linear programming and read $x$ from \Cref{eq:bind-original}. By \Cref{eq:curvature}, $\|x-\hat x\|_2\le\sqrt{8\eta}<\beta$. Round every coordinate within $\beta$ of zero or one to that value, obtaining $\bar x$. Every coordinate of $\hat x$ that is zero or one is recovered, and $\norm{\bar x-\hat x}\le2\beta$. Hence $\nu\nabla f$ changes by at most $\beta$ in maximum norm. Whenever a one-sided condition is required at $\bar x$, it was also required at $\hat x$. Since $21\beta/\nu<\tau$, the rational point $\bar x$ solves \Cref{eq:box}.

All alternatives of the constructed instance are listed explicitly and have polynomial encoding length. The decoding uses only sums of costs, linear programming and rounding. Every allocation in the BE core is valid, so this proves CLS-hardness.
\end{proof}

The proof uses only that the given allocation is valid. This holds for every allocation in the zero-externality core, which gives the following result.

\begin{corollary}\label{cor:zero}
Under polynomial-time search reductions, computing a rational allocation in the zero-externality core on axes-cutting instances is CLS-complete. Hardness holds even with equal entitlements.
\end{corollary}

In both hardness results, it suffices to protect coalitions of exactly half the agents, and each alternative in the constructed instances charges at most two agents. By \Cref{prop:refinement,lem:integer}, computing a rational allocation that passes the test in \Cref{eq:test} is CLS-complete as well. Since passing the test can be verified in polynomial time, this holds even under the convention that solutions of problems in CLS must be verifiable in polynomial time.

\section{Computing Allocations in the Completion Core}\label{sec:completion}
For the completion core, we subtract costs from a constant to obtain an instance with divisible public goods. We use this transformation for the algorithm in this section and, in the reverse direction, for the hardness of verification in \Cref{sec:completion-check}.

\begin{proof}[Proof of \Cref{thm:completion}]
Define the \emph{savings} of agent $i$ at alternative $a$ as $v_{ia}=c_i^{\max}-c_{ia}$. \citet{CEPS26} introduce this transformation and show that, for equal entitlements, an allocation maximizing Nash welfare with respect to the savings is in the completion core. We view the alternatives as public projects, with $v_{ia}$ as the nonnegative value of agent $i$ for project $a$ and $b_i$ as her share of the budget. Each agent has a positive value for some project, since she has at least two distinct costs. For an allocation $x$, let $v_i(x)=\sum_a v_{ia}x_a=c_i^{\max}-c_i(x)$. The inequalities in \Cref{eq:completion} are equivalent to
\[
 b(S)v_i(y)\ge v_i(x)\qquad(i\in S).
\]
Hence $x$ is in the completion core if and only if no nonempty coalition $S$ can spend its share $b(S)$ of the budget on the projects so that every member has value at least $v_i(x)$ and some member has a strictly higher value. Allowing the coalition to leave part of its share unspent makes no difference, since values are nonnegative. This is precisely the core for divisible public goods, for which \citet{PublicCore26} give a strongly polynomial algorithm that computes a rational allocation. The transformation requires only computing row maxima and subtracting.
\end{proof}

Given a rational $\varepsilon\in(0,1]$, the algorithm of \citet{PublicCore26} can also guarantee $(1+\varepsilon)$-approximate weighted proportional fairness with respect to the savings, using a number of arithmetic operations polynomial in $n$, $m$ and $\log(1/\varepsilon)$. This condition compares ratios of savings, whereas \Cref{eq:pf} compares ratios of costs.

\section{Verifying Core Membership}\label{sec:verification}
This section proves \Cref{thm:verification}, along with the hardness of verifying membership in the zero-externality core. An allocation outside the BE core or the zero-externality core has a certificate consisting only of a coalition $S$. If the allocation is not strictly positive, we can reject it immediately, as shown after \Cref{def:be}. Otherwise, for a fixed coalition $S$, the inequalities in \Cref{eq:be} are linear in $y$ and $\alpha$. We fix $\alpha=0$ for the zero-externality core, and for the BE core we may fix $\alpha=0$ if $S=N$, since the inequalities then do not depend on $\alpha$. We maximize the sum of the slacks in the inequalities for the members of $S$. This linear program is bounded, since costs are nonnegative, and $S$ blocks if and only if it is feasible and has a positive optimum. For the completion core, we maximize the sum of the slacks in \Cref{eq:completion} in the same way. Thus all three verification problems belong to coNP. In the rest of this section, we prove hardness and give the algorithm for the completion core on axes-cutting instances.

\subsection{The BE Core}\label{sec:sat}
\begin{proposition}\label{prop:be-check}
Verifying membership in the BE core is strongly coNP-complete on axes-cutting instances with equal entitlements, even if the given allocation uses a single alternative, is PO, and is in the zero-externality core.
\end{proposition}
\begin{proof}
We reduce from the satisfiability of a 3-CNF formula. We construct the supporting face of the given allocation so that some coalition cannot be protected by weights in this face exactly when the formula is satisfiable.

\emph{A family of supporting weights.}
Introduce two agents $f,g$, one agent for each Boolean variable, and two more agents $j^+,j^-$ for each clause $j=1,\ldots,m$. Let $n$ be the number of agents. We define vectors $v^0,\ldots,v^m\in\R^n$. Set $v^0=e_f-e_g$, and for $j\ge1$ define $v^j$ by
\[
 v^j\cdot\chi=\sum_{\ell\text{ in clause }j} L_\ell(\chi)
  -\frac{\chi_f-\chi_g}{2}+\frac{\chi_{j^+}-\chi_{j^-}}4,\qquad
 L_u(\chi)=\chi_u-\chi_g,\quad
 L_{\neg u}(\chi)=\chi_f-\chi_u ,
\]
where $u$ ranges over the Boolean variables. The coordinates of each of these vectors sum to zero. At a binary vector $\chi$, the inequality $v^0\cdot\chi>0$ forces $\chi_f=1$ and $\chi_g=0$. The literal terms then count the true literals in clause $j$. Since the last term has absolute value at most $1/4$, we have $v^j\cdot\chi>0$ exactly if clause $j$ is satisfied. Consequently, all the products $v^0\cdot\chi,\ldots,v^m\cdot\chi$ can be positive simultaneously if and only if the formula is satisfiable.

The given allocation selects a baseline alternative with cost vector $\one$. In this proof, we normalize the weights in its supporting face to sum to $n$, that is, we multiply the weights of \Cref{sec:weights} by $n$. We want the set of these weights to be
\[
 \mathcal F=\conv\{\one+\rho v^j:0\le j\le m\},\qquad \rho=1/16 .
\]
Every coordinate of every vector in $\mathcal F$ is at least $3/4$.

\emph{Realizing the face.}
The two agents $j^+$ and $j^-$ introduced for each clause $j$ allow us to read off the coefficients of a convex combination from the weights. On the hyperplane $\sum_i w_i=n$, define
\[
 \lambda_j=4(w_{j^+}-1)/\rho\quad(j\ge1),\qquad
 \lambda_0=1-\sum_{j=1}^m\lambda_j .
\]
Impose $\lambda_j\ge0$ for every $j\ge0$ and $w=\one+\rho\sum_{j=0}^m\lambda_jv^j$. These conditions describe precisely $\mathcal F$. Substitute the formulas for the $\lambda_j$, replace each constant by the same constant times $\sum_i w_i/n$, and split each equality into two inequalities. This gives polynomially many homogeneous inequalities $h\cdot w\ge0$, whose coefficients have a common denominator dividing $64n$ and polynomially bounded magnitude.

For each of these inequalities, add an alternative with cost vector $\one+\gamma h$, where $\gamma=1/(2\max\{1,\lceil\max_h\norm h\rceil\})$, so that every entry is at least $1/2$. Also include the axes $4n e_i$. On the normalization hyperplane, the constraints given by the added alternatives are exactly the homogeneous inequalities, and the constraints given by the axes are slack on $\mathcal F$. Thus $\mathcal F$ is exactly the set of normalized supporting weights. Since these weights are positive, the baseline is PO. The only alternatives that charge no agent outside a given proper coalition are the axes of its members. A mixture of these has total cost $4n$, whereas the bounds in \Cref{eq:be} at $\alpha=0$ allow the members a total cost of only $n$. Hence the baseline is in the zero-externality core.

\emph{Decoding a block.}
By \Cref{lem:line} and the discussion following it, the baseline is in the BE core if and only if, for every coalition $S$, some $w\in\mathcal F$ satisfies $\sum_{i\in S}w_i=|S|$. For the generating points $w=\one+\rho v^j$ of $\mathcal F$, we have $\sum_{i\in S}w_i-|S|=\rho v^j\cdot\one_S$. For a given $S$, no such $w$ exists if and only if these products are all positive or all negative. Replacing $S$ by its complement reverses every sign. Therefore, the baseline is outside the BE core if and only if the formula is satisfiable. The costs have polynomially bounded numerators and a polynomially bounded common denominator, which proves strong hardness.
\end{proof}

\subsection{The Zero-Externality Core}\label{sec:match}
The given allocation in \Cref{prop:be-check} is always in the zero-externality core. We therefore need a different reduction to show that verifying membership in the zero-externality core is hard. Here it is already hard to identify a coalition that blocks while keeping all costs internal.

\citet{MMT26} reduce from three-dimensional matching to show that verifying membership in the weak core of linear production games is hard. As in their reduction, we introduce an agent for each vertex and each triple, duplicate triples, start from an allocation at which all agents are equally well off (with utility one in their reduction and cost one in ours), and use the size of a blocking coalition and the vertices it covers to force a perfect matching. The anchor agent and the choice of costs, which limit the total mass of the alternatives a coalition can use, are specific to our setting.

\begin{proposition}\label{prop:zero-check}
Verifying membership in the zero-externality core is strongly coNP-complete on axes-cutting instances with equal entitlements, even if the given allocation uses a single alternative and is PO.
\end{proposition}
\begin{proof}
We reduce from perfect three-dimensional matching~\citep{Karp72} on three classes of size $k\ge2$ with $m\ge k+1$ labeled triples. The bound on $m$ is without loss of generality. If there are fewer than $k$ triples, there is no perfect matching, and otherwise we may repeat a triple with a new label. Introduce an anchor agent, one agent for each vertex, and one agent for each label. Put
\[
 n=1+3k+m,\qquad L=100n^4,\qquad \theta=4+1/k+1/(4k^2).
\]
The given allocation selects a baseline alternative with cost vector $\one$. Include all axes $Le_i$. For each triple, include one alternative that has cost $n/(\theta k)$ for the anchor and cost $n/\theta$ for the label and each of the three vertices of the triple, and cost zero for all other agents. To see that the baseline is PO, note that $n\ge 4k+2>\theta k$, and consider the cost of the anchor plus $1/(2n^2)$ times the total cost of the other agents. For the baseline this is less than $1+1/(2n)$. For every axis it is at least $L/(2n^2)>2$. For every triple it is more than $n/(\theta k)\ge 1+(n-\theta k)/n$, where $n-\theta k\ge1-1/(4k)$. The baseline thus uniquely minimizes this positive combination of the costs.

A perfect matching gives a coalition of the anchor, all $3k$ vertices and the $k$ labels of the selected triples. A uniform mixture over the selected triples has cost $n/(\theta k)<n/(4k+1)$ for each member and zero for each outsider. Hence this coalition blocks at externality zero.

Conversely, suppose that a coalition $S$ blocks at externality zero. It is proper, since the baseline is PO, and it can use only alternatives that charge no agent outside $S$. Multiplying the probabilities by $|S|$, we obtain a packing of these alternatives of total mass $|S|$ that has cost at most $n$ for every member. The baseline is unavailable, and the axes have total mass at most $n^2/L<1$. Hence some triple is used, so the anchor belongs to $S$.

Let $h$ and $r$ be the numbers of labels and vertices in $S$, and let $t=\min\{h,r/3,k\}$. The triples have total mass at most $\theta t$, by the bounds on the costs of the labels, the vertices and the anchor. As $h+r\ge4t$ and $|S|=1+h+r$,
\[
 \frac{n^2}{L}\ \ge\ 1+h+r-\theta t
 \ \ge\ 1-\left(\frac1k+\frac1{4k^2}\right)t .
\]
If $t<k$, then $t\le k-1/3$ and the last quantity is at least $1/(12k)>n^2/L$, a contradiction. If $t=k$ but $h>k$, then $1+h+r-\theta t\ge1-1/(4k)>n^2/L$, again a contradiction. Therefore $h=k$ and $r=3k$. If the triples with labels in $S$ do not form a matching, they cover at most $3k-1$ vertices. The bounds on the costs of these vertices alone then limit the total mass of the triples to $\theta(k-1/3)$, and the first case applies with $t$ replaced by $k-1/3$. Hence these triples form a perfect matching. The costs have polynomially bounded numerators and a polynomially bounded common denominator, which proves strong hardness.
\end{proof}

\subsection{The Completion Core}\label{sec:completion-check}
\begin{proposition}\label{prop:completion-check}
Verifying membership in the completion core is strongly coNP-complete, even if entitlements are equal, all costs are positive, and the given allocation uses a single alternative and is PO.
\end{proposition}
\begin{proof}
\citet{PublicCore26} show that verifying membership in the core for divisible public goods is strongly coNP-complete, even with equal budgets and for a Pareto optimal allocation that funds a single project, building on the hardness result of \citet{MMT25,MMT26} for the weak core. Every agent in their model has a positive value for some project. Given such an instance with values $v_{ia}$, add a project of value zero to all agents. A coalition that funds the new project can redirect this spending to any other project without decreasing the utility of any member. Hence the change preserves both the core membership and the Pareto optimality of the given allocation.

Set $c_i^{\max}=1+\max_a v_{ia}$ and $c_{ia}=c_i^{\max}-v_{ia}$ for all projects $a$, including the added one. All costs are positive and every agent has at least two distinct costs. The added alternative has cost $c_i^{\max}$ for every agent $i$, so $c_i^{\max}$ is indeed her maximum cost. The savings defined in \Cref{sec:completion} are exactly the values $v_{ia}$. By the equivalence shown there, the given allocation is in the completion core if and only if it is in the core of the instance with public goods. The transformation preserves PO and polynomial bounds on the numbers in the instance.
\end{proof}

\begin{proposition}\label{prop:axis-check}
On axes-cutting instances, membership in the completion core can be verified in strongly polynomial time.
\end{proposition}
\begin{proof}
The grand coalition blocks an allocation $x$ exactly if $x$ is not PO. We check this by minimizing the total cost over all allocations $y$ with $c_i(y)\le c_i(x)$ for all $i$, using the strongly polynomial algorithm for linear programming of \citet{OAI}.

Let $S$ be a nonempty proper coalition. An axis of an agent outside $S$ gives every member of $S$ cost zero, the lowest possible. Thus, writing $r_i=c_i(x)/c_i^{\max}$, the coalition $S$ blocks if and only if
\begin{equation}\label{eq:threshold}
 r_i\ge1-b(S)\quad(i\in S)\qquad\text{and}\qquad
 r_i>1-b(S)\quad\text{for some }i\in S.
\end{equation}
For each agent $j$ and each $t\in\{r_1,\ldots,r_n\}$, let $S_{j,t}=\{i\ne j:r_i\ge t\}$. We claim that if some nonempty proper coalition satisfies \Cref{eq:threshold}, then so does one of the at most $n^2$ nonempty coalitions of this form. Given such a coalition $S$, take any $j\notin S$ and let $t=\min_{i\in S}r_i$. The coalition $S_{j,t}$ is proper and contains $S$, and each of its members has $r_i\ge t\ge1-b(S)\ge1-b(S_{j,t})$. The strict inequality for a member of $S$ also persists. It therefore suffices to test \Cref{eq:threshold} for each of these coalitions, which requires only sums and comparisons.
\end{proof}

\begin{proof}[Proof of \Cref{thm:verification}]
Membership in coNP was shown at the beginning of this section. The remaining claims are \Cref{prop:be-check,prop:completion-check,prop:axis-check}.
\end{proof}

\FloatBarrier
\bibliography{public-bads-computation}
\end{document}